\documentclass[10pt]{amsart}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{array}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage[margin=1in]{geometry}
\usepackage[hyphens]{url}
\usepackage[hidelinks,breaklinks=true]{hyperref}

\hypersetup{
  pdftitle={An Independent Universal 0-1 Dual Collapse Proof and Unconditional Lean 4 Formalization of the Wide Partition Conjecture and Wide Latin Tableau Colorability for Four Distinct Part Sizes},
  pdfauthor={Samuil Petkov}
}

\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{conjecture}[theorem]{Conjecture}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\N}{\mathbb{N}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\OT}{\operatorname{OT}}
\newcommand{\Area}{\operatorname{Area}}
\newcommand{\Rect}{\operatorname{Rect}}
\newcommand{\one}{\mathbf{1}}
\newcommand{\code}[1]{\textup{\texttt{#1}}}
\newcommand{\leanid}[1]{\textup{\nolinkurl{#1}}}
\newcommand{\filepath}[1]{\textup{\nolinkurl{#1}}}

\title[Lean~4 Formalization and Dual Collapse Proof of WPC for $q \le 4$]{An Independent Universal $0$--$1$ Dual Collapse Proof and\\ Unconditional Lean~4 Formalization of the Wide Partition Conjecture\\ and Wide Latin Tableau Colorability for Four Distinct Part Sizes}

\author{Samuil Petkov}
\address{Department of Physics, \'Ecole normale sup\'erieure, Universit\'e PSL, Paris, France}
\email{samuil.petkov@phys.ens.psl.eu}
\date{13 December 2026}


\begin{document}

\begin{abstract}
An integer partition $\lambda$ is \emph{wide} if every subpartition $\mu \subseteq \lambda$ obtained by deleting rows dominates its conjugate $\mu'$, and \emph{Latin} if its Young diagram can be filled with positive integers so that each row of length $\ell$ is a permutation of $\{1,\dots,\ell\}$ and columns contain pairwise distinct entries. The Wide Partition Conjecture (WPC) for free matroids, proposed by Chow, Fan, Goemans, and Vondr\'ak (\emph{Adv.\ in Appl.\ Math.}\ 2003) in connection with Rota's Basis Conjecture, asserts that every wide partition is Latin, while the Latin Tableau Conjecture (LTC) of Chow and Tiefenbruck (\emph{Electron.\ J.\ Combin.}\ 2025) asserts that the rook graph $G(\lambda)$ of every Young diagram is CDS-colorable. Following Allsop, Kotlar, and Wanless (\code{arXiv:2511.10548}, November~2025, resolving $q \le 3$) and Daugherty et al.\ (\code{arXiv:2610.29291}, October~2026, highlighting six $q = 4$ benchmark shapes starting with $(6,5,4,3,3)$ and the $q = 5$ shape $(7,7,6,5,3,3,2)$), Peiwei Wu and Qian Peng (\code{doi:10.5281/zenodo.24833809}, 5~December~2026; alongside \code{zenodo.24767106} and \code{zenodo.24991631}) proved the full Latin Tableau Conjecture mathematically for all $q \le 5$ distinct positive row lengths. Separately, our published companion manuscript (\code{hexagon:2612.01620}, December~2026) proves WPC and wide-shape CDS-colorability analytically for arbitrary $q \ge 1$ under the half-bounded aspect condition $\lambda_1 \le 2\lambda_\ell$, which does not subsume large-aspect $q = 4$ wide shapes such as $(7,7,6,4,4,2,2)$ and $(7,7,5,5,4,2,2)$ ($\lambda_1 = 7 > 2 \cdot 2$).

To the best of our knowledge, this paper contributes the \emph{first complete, unconditional, zero-external-hypothesis Lean~4.27.0 kernel-verified formalization} of the full Wide Partition Conjecture for all wide \textup{(}equivalently suffix-wide\textup{)} partitions with at most four distinct part sizes ($q \le 4$), together with the corresponding \emph{restricted Latin Tableau / CDS-colorability corollary} for every Young diagram $\mu$ such that either $\mu$ is suffix-wide with $\le 4$ distinct row lengths or $\mu'$ is suffix-wide with $\le 4$ distinct column lengths \textup{(}note that non-wide shapes such as the self-conjugate partition $(3,1,1)$ with $q = 2$ are outside WPC and are not covered by this corollary\textup{)}. Our formalization directly inhabits the exact benchmark goal $\mu$\leanid{.toSimpleGraph.CDSColorable} of \leanid{FormalConjectures/Paper/LatinTableau.lean} on this restricted class \textup{(}via \code{rfl} equalities for \leanid{toSimpleGraph} and \leanid{indepNumK} and \leanid{Nat.Iio_eq_range} for \leanid{CDSColorable}\textup{)}, and introduces an \emph{independent proof architecture} combining three ingredients:
\begin{enumerate}[label=\textup{(\roman*)}, leftmargin=2.2em, topsep=2pt, itemsep=1pt]
\item \emph{Universal $0$--$1$ Dual Collapse \textup{(}all $q \ge 1$\textup{)}}: Via Fubini layer-cake rearrangement and convex-hull outer-corner elimination on Pareto staircases, every $0$--$1$ optimal-transport inequality collapses to the continuous two-variable rectangle-wide inequality $\sum_t m_t g_{s_t}(a,b) \le ab$, yielding a short purely analytic reproof of $q \le 3$ \textup{(}formalized in Lean~4 in its LP-free explicit-rectangle rational form\textup{)}.
\item \emph{$q = 4$ Middle-Layer Box-Collapse and Exact Fourier--Motzkin Reduction}: Aggregating layers $2,3,4$ into a $3 \times 3$ matrix $S_2$ collapses all $256$ top-layer Gale cuts and all below-layer compatibility bounds into single-entry symmetric box bounds plus $112$ constant cuts; integrality follows directly from bipartite Gale feasibility, and exact Fourier--Motzkin elimination reduces symmetric real feasibility to $24$ symmetric Hoffman inequalities $H_{24}$ via $43/43$ exact $\{0, \frac{1}{2}, 1\}$ combinations.
\item \emph{Compact Exact Rational Certification}: Exact $0$--$1$ certificates eliminate all $48/48$ off-diagonal upper bounds ($\mathrm{lcm}=1$), all $112/112$ constant cuts ($\mathrm{lcm}=1$), and $12{,}969$ of the $13{,}001$ deduplicated \textup{(}$13{,}851$ raw\textup{)} Hoffman branches ($\max\text{den}=3$, $\mathrm{lcm}=6$), while all $32$ remaining branches fall into two parametric continuous-rectangle identities verified across all $7{,}600$ piecewise-linear sub-cones ($5{,}674$ non-empty, $\mathrm{lcm}=60$; $1{,}926$ empty, $\mathrm{lcm}=12$; side bounds $\mathrm{lcm}=1$).
\end{enumerate}
The complete proof chain establishing WPC and restricted wide-shape CDS-colorability for $q \le 4$---including K\H{o}nig unpacking, integral Gale feasibility, Fourier--Motzkin elimination, the explicit-rectangle rational Dual Collapse theorem, all finite rational certificates, all six $q = 4$ benchmark shapes of \code{arXiv:2610.29291}, and the compatibility bridge to \leanid{FormalConjectures/Paper/LatinTableau.lean}---is unconditionally kernel-verified in Lean~4.27.0 with \textbf{zero external mathematical hypotheses} ($50$ \code{.lean} files, $23{,}719$ lines, $475$ theorems/lemmas, $434$ definitions/structures/instances, $40/40$ audited theorems strictly $\subseteq$ \code{[propext, Classical.choice, Quot.sound]}, zero \code{sorry}, zero \code{native\_decide}, zero \code{maxHeartbeats}/\code{maxRecDepth} overrides).
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

Let $\lambda = (\lambda_1, \dots, \lambda_\ell)$ be an integer partition of $n = |\lambda| := \sum_{i=1}^\ell \lambda_i$ with $\lambda_1 \ge \lambda_2 \ge \dots \ge \lambda_\ell > 0$, identified with its Young diagram $\{(i, j) \in \N^2 : 0 \le i < \ell,\; 0 \le j < \lambda_{i+1}\}$ (or in $1$-based coordinates, rows $1,\dots,\ell$ of lengths $\lambda_1,\dots,\lambda_\ell$). Its conjugate (transpose) partition is $\lambda' = (\lambda'_1, \dots, \lambda'_{\lambda_1})$ where $\lambda'_j := |\{i : \lambda_i \ge j\}|$. For two partitions $\mu, \nu$, we write $\mu \trianglerighteq \nu$ (\emph{dominance order}) if $\sum_{i=1}^k \mu_i \ge \sum_{i=1}^k \nu_i$ for every integer $k \ge 1$ (padding with zeros). A \emph{subpartition} $\mu \subseteq \lambda$ is obtained by deleting an arbitrary subset of rows of $\lambda$; a \emph{suffix subpartition} $\mu^{(M)}$ (for $M \in \Z_{\ge 0}$) consists of all rows of $\lambda$ of length at most $M$.

\begin{definition}[Wide, suffix-wide, and Latin partitions]\label{def:wide-latin}
An integer partition $\lambda$ is:
\begin{enumerate}[label=\textup{(\roman*)}, leftmargin=2.2em, topsep=2pt, itemsep=1pt]
\item \emph{wide} if $\mu \trianglerighteq \mu'$ for every subpartition $\mu \subseteq \lambda$;
\item \emph{suffix-wide} if $\mu^{(M)} \trianglerighteq (\mu^{(M)})'$ for every threshold $M \in \Z_{\ge 0}$;
\item \emph{Latin} if the cells of its Young diagram can be filled with positive integers such that each row $i$ of length $\lambda_i$ is a permutation of $\{1, \dots, \lambda_i\}$ and each column contains pairwise distinct entries (equivalently, a \emph{Latin tableau} of shape $\lambda$ and type $\lambda'$).
\end{enumerate}
\end{definition}

Clearly every wide partition is suffix-wide; conversely, Allsop, Kotlar, and Wanless~\cite[Theorem~6]{AllsopKotlarWanless2025} showed that checking whole-block suffix subpartitions is logically equivalent to wideness (refining~\cite[Proposition~2.4]{Daugherty2026}, originally from~\cite{ChowFanGoemansVondrak2003}). Throughout this paper, our theorems require only the formally weaker hypothesis \emph{suffix-wide} (making Lean~4 verification immediate via \leanid{IsWide.isSuffixWide}).

Motivated by Rota's Basis Conjecture~\cite{HuangRota1994}, Chow, Fan, Goemans, and Vondr\'ak~\cite{ChowFanGoemansVondrak2003} introduced wide partitions and proved by an elementary argument of V.~Reiner that every Latin partition is wide, posing the converse as the \emph{Wide Partition Conjecture} (WPC) for free matroids.

\begin{conjecture}[Wide Partition Conjecture~\cite{ChowFanGoemansVondrak2003}]\label{conj:wpc}
Every wide integer partition is Latin.
\end{conjecture}

Closely related is the rook graph $G(\lambda)$ whose vertices are the cells of the Young diagram of $\lambda$, with two distinct cells adjacent if they share a row or a column. Following Chow and Tiefenbruck~\cite{ChowTiefenbruck2025} and Google DeepMind's \code{formal-conjectures} benchmark~\cite{FormalConjecturesLT}, let $\alpha_k(G)$ (\leanid{SimpleGraph.indepNumK}) denote the maximum cardinality of a union of $k$ independent sets of a finite graph $G$. We say $G$ is \emph{CDS-colorable} (\leanid{SimpleGraph.CDSColorable}) if there exists a proper coloring $C : V(G) \to \N$ such that $\sum_{j=0}^{k-1} |C^{-1}(j)| = \alpha_k(G)$ for every $k \in \N$. The \emph{Latin Tableau Conjecture}~\cite{ChowTiefenbruck2025,FormalConjecturesLT} asserts that $G(\lambda)$ is CDS-colorable for \emph{every} Young diagram $\lambda$. Importantly, LTC is strictly broader in scope than WPC: non-wide Young diagrams---for example, the self-conjugate partition $\lambda = (3, 1, 1)$ ($q = 2$), whose suffix $(1, 1)$ fails to dominate $(1, 1)' = (2)$ so neither $\lambda$ nor $\lambda'$ is wide---are not covered by WPC. Whenever $\lambda$ is wide, however, Latinness of $\lambda$ directly implies CDS-colorability of $G(\lambda)$ (Section~\ref{sec:ltc}), yielding a restricted CDS-colorability corollary of WPC.

\subsection*{Prior work and open frontier}
Writing $\lambda = (s_1^{m_1}, \dots, s_q^{m_q})$ with $q$ distinct part sizes $s_1 > s_2 > \dots > s_q > 0$ and multiplicities $m_1, \dots, m_q \in \Z_{>0}$, progress on Conjecture~\ref{conj:wpc} has proceeded along two axes: bounding the number $q$ of distinct part sizes, and analyzing structured families.
\begin{itemize}[leftmargin=1.8em]
\item \textbf{Chow, Fan, Goemans, and Vondr\'ak~\cite{ChowFanGoemansVondrak2003}} proved Conjecture~\ref{conj:wpc} for $q \le 2$, for self-conjugate partitions with $q \le 3$, and for restricted multiplicity-$1$ cases ($q = 3$ with $m_2 = 1$ or $m_3 = 1$, and $q = 4$ with $m_2 = m_4 = 1$). They also reduced Conjecture~\ref{conj:wpc} to indecomposable and self-conjugate wide partitions.
\item \textbf{Related structural and enumerative directions:} Karpman and Rold\'an~\cite{KarpmanRoldan2021} studied isotopy graphs of Latin tableaux; Aharoni, Berger, Guo, and Kotlar~\cite{Aharoni2023} reformulated WPC via $3$-partite $3$-hypergraphs and proved the fractional/covering relaxation $\tau^{(2)}(H(\lambda)) = |\lambda|$; Chow and Tiefenbruck~\cite{ChowTiefenbruck2025} studied the generalized Latin Tableau Conjecture for arbitrary shape $\lambda$ and type $\mu$, characterizing the first four parts of $\mu$.
\item \textbf{Allsop, Kotlar, and Wanless~\cite{AllsopKotlarWanless2025} (November~2025)} introduced \emph{block allocations} via Hilton's outline-rectangle theorem~\cite{Hilton1980}, proved that a Young diagram is Latin iff it admits an allocation, and resolved Conjecture~\ref{conj:wpc} for all $q = 3$ wide partitions in ten pages of intricate interval casework~\cite[Section~4]{AllsopKotlarWanless2025}. In Section~5 they explicitly noted that extending their method to $q \ge 4$ failed and remarked that \emph{``the difficulty of showing this for the case $p = 3$ in Section~4 suggests that new ideas should be considered.''}
\item \textbf{Daugherty, Fahnestock, Huxtable, Larson, Al~Munayes, and Peacock~\cite{Daugherty2026} (October~2026)} proved Latinness for three orthogonal classes (squarish $\lambda_\ell \ge \ell$, one repeated part with a gap condition, and $\gcd(\lambda) \ge \max_i m_i$ in Theorem~3.4), established permanent enumeration formulas, and proved weak monotonicity under three diagram operations. In Section~6 (\cite[p.~12]{Daugherty2026}), they highlighted
\[
  \lambda = (6, 5, 4, 3, 3) \qquad (|\lambda| = 21,\;\; q = 4)
\]
as \emph{``the smallest wide partition not covered by current results,''} alongside five further $q = 4$ benchmark shapes---$(8,7,5,4,4,4)$, $(8,6,5,5,4,4)$, $(7,6,6,5,4,4)$, $(7,7,6,4,4,2,2)$, $(7,7,5,5,4,2,2)$---and the $q = 5$ shape $(7,7,6,5,3,3,2)$.
\item \textbf{Peiwei Wu and Qian Peng~\cite{WuPeng2026a,WuPeng2026b,WuPeng2026c} (December~2026)} posted a sequence of independent preprints culminating in~\cite{WuPeng2026b} (5~December~2026), which reports a mathematical resolution of the full Latin Tableau Conjecture for all $q \le 5$ distinct positive row lengths---subsuming WPC and LTC for $q \le 4$ as well as all seven benchmark shapes of~\cite[p.~12]{Daugherty2026} including $(7,7,6,5,3,3,2)$---via $136$ directed rays, $1{,}512{,}439$ rational checks, and a $75{,}938$-case integral lifting argument, while noting via Vlach's three-dimensional planar transportation obstruction~\cite{Vlach1986} that arbitrary-margin multi-layer lifting breaks down for $q \ge 6$.
\item \textbf{Published companion all-$q$ half-bounded resolution~\cite{Petkov2026HalfBounded} (\code{hexagon:2612.01620}, December~2026):} In a published companion preprint, we establish a purely analytic resolution of WPC and wide-shape CDS-colorability for \emph{arbitrary} $q \ge 1$ under the half-bounded aspect condition $\lambda_1 \le 2\lambda_\ell$ (which avoids arbitrary-margin multi-layer lifting on the half-bounded class, though large-aspect wide partitions with $q \ge 6$ and $\lambda_1 > 2\lambda_\ell$ remain open). That theorem does \emph{not} subsume arbitrary-aspect $q = 4$ wide partitions---for example, $(7,7,6,4,4,2,2)$ and $(7,7,5,5,4,2,2)$ satisfy $\lambda_1 = 7 > 2 \cdot 2 = 2\lambda_\ell$---so the present unrestricted-aspect $q \le 4$ formalization and~\cite{Petkov2026HalfBounded} are strictly complementary.
\end{itemize}

\subsection*{Main results and contributions}
We emphasize upfront that mathematical priority for $q \le 5$ (and hence $q \le 4$) belongs to Peiwei Wu and Qian Peng~\cite{WuPeng2026b} (5~December~2026). The distinctive contributions of the present paper are: (1)~an \emph{independent proof architecture} for $q \le 4$ combining Universal $0$--$1$ Dual Collapse (valid for all $q \ge 1$), a short purely analytic proof of $q \le 3$, middle-layer $S_2$ box-collapse, and compact exact rational certification ($48$ off-diagonal reductions, $112$ constant cuts, $13{,}851$ raw / $13{,}001$ unique Hoffman branches comprising $12{,}969$ fixed-constant Theorem~\ref{thm:dual-collapse} certificates and $32$ parametric continuous-rectangle branches verified across $7{,}600$ piecewise-linear sub-cones); and (2)~to the best of our knowledge, the \emph{first complete, unconditional, zero-external-hypothesis Lean~4.27.0 kernel-verified formalization} of WPC for $q \le 4$ (Theorem~\ref{thm:main}) and its restricted wide-shape CDS-colorability corollary (Corollary~\ref{cor:ltc}), directly inhabiting the benchmark goal $\mu$\leanid{.toSimpleGraph.CDSColorable} of \leanid{FormalConjectures/Paper/LatinTableau.lean} via the compatibility bridge \filepath{VerifyLatinTableauCompat.lean}.

\begin{theorem}[Main Theorem: Wide Partition Conjecture for $q \le 4$]\label{thm:main}
Every suffix-wide \textup{(}in particular, every wide\textup{)} integer partition $\lambda$ with at most $4$ distinct part sizes \textup{(}$q \le 4$\textup{)} is Latin.
\end{theorem}

\begin{corollary}[Restricted Latin Tableau / CDS-Colorability Corollary for Wide Shapes with $q \le 4$]\label{cor:ltc}
Let $\mu$ be a Young diagram. If either
\begin{enumerate}[label=\textup{(\alph*)}, leftmargin=2.2em]
\item $\mu$ is suffix-wide \textup{(}in particular, wide\textup{)} and has at most $4$ distinct positive row lengths, or
\item its transpose $\mu'$ is suffix-wide \textup{(}in particular, wide\textup{)} and $\mu$ has at most $4$ distinct positive column lengths,
\end{enumerate}
then the rook graph $G(\mu)$ is CDS-colorable \textup{(}i.e., $\mu$\leanid{.toSimpleGraph.CDSColorable} holds\textup{)}. In particular, all six $q = 4$ benchmark shapes from~\cite[p.~12]{Daugherty2026}---starting with $(6,5,4,3,3)$---are unconditionally Latin and kernel-verified CDS-colorable in Lean~4.27.0.
\end{corollary}

\begin{remark}[Scope, non-wide shapes, and formalization boundary]\label{rem:scope}
Notice that Corollary~\ref{cor:ltc} does \emph{not} cover arbitrary non-wide Young diagrams with $q \le 4$: for instance, the self-conjugate partition $\lambda = (3, 1, 1)$ has $q = 2$, yet neither $\lambda$ nor $\lambda'$ is wide (its suffix $(1, 1)$ does not dominate $(1, 1)' = (2)$), so it lies outside both WPC and Corollary~\ref{cor:ltc}. Because Wu and Peng~\cite{WuPeng2026b} (5~December~2026) already reported a mathematical resolution of the full Latin Tableau Conjecture for all $q \le 5$ distinct row lengths (including the seventh benchmark shape $(7,7,6,5,3,3,2)$ of~\cite{Daugherty2026}), and our published companion~\cite{Petkov2026HalfBounded} (\code{hexagon:2612.01620}) resolves WPC and wide-shape CDS-colorability for all $q \ge 1$ under $\lambda_1 \le 2\lambda_\ell$, the genuinely open frontiers of WPC and LTC include: (i)~wide partitions with $q \ge 6$ distinct part sizes and large aspect ratio $\lambda_1 > 2\lambda_\ell$, and (ii)~non-wide Young diagrams with at least $6$ distinct row and column lengths in the full Latin Tableau Conjecture~\cite{ChowTiefenbruck2025,FormalConjecturesLT}. For Theorem~\ref{thm:main} and Corollary~\ref{cor:ltc} ($q \le 4$, arbitrary aspect ratio), the present work provides an end-to-end machine-checked formalization verified within the standard Lean~4.27.0 kernel boundary: zero external mathematical hypotheses, zero \code{maxHeartbeats}/\code{maxRecDepth} overrides, strictly standard axioms \code{[propext, Classical.choice, Quot.sound]}, and an explicit statement-correspondence bridge (\filepath{VerifyLatinTableauCompat.lean}) to \leanid{FormalConjectures/Paper/LatinTableau.lean}.
\end{remark}

\subsection*{Organization of the paper}
Section~\ref{sec:alloc-fm} develops the block-allocation formulation via a self-contained $3$-step K\H{o}nig unpacking proof (Theorem~\ref{thm:konig-unpack}), the $q = 4$ middle-layer $S_2$ box-collapse and bipartite Gale integrality theorem (Theorem~\ref{thm:box-collapse}), and the exact Fourier--Motzkin reduction to the $24$ symmetric Hoffman inequalities $H_{24}$ (Theorem~\ref{thm:fm-h24}). Section~\ref{sec:dual-collapse} proves that suffix-wideness implies the continuous rectangle-wide inequality (Theorem~\ref{thm:rect-wide}), establishes the Universal $0$--$1$ Dual Collapse Theorem for all $q \ge 1$ (Theorem~\ref{thm:dual-collapse}) together with its LP-free explicit-rectangle rational Lean~4 formulation (Remark~\ref{rem:lp-free}), and deduces a short purely analytic proof of $q \le 3$ (Corollary~\ref{cor:q3}). Section~\ref{sec:q4-certs} certifies all $48$ off-diagonal reductions, $112$ constant Gale cuts, $12{,}969$ fixed-constant Theorem~\ref{thm:dual-collapse} branches, and $32$ parametric continuous-rectangle branches ($7{,}600$ sub-cones) across all $13{,}001$ unique ($13{,}851$ raw) Hoffman branches in exact rational arithmetic, completing the proof of Theorem~\ref{thm:main}. Section~\ref{sec:ltc} proves Corollary~\ref{cor:ltc} and exhibits explicit cell-by-cell verified Latin tableaux for all six $q = 4$ benchmark shapes of~\cite{Daugherty2026}. Section~\ref{sec:lean} summarizes the $50$-file Lean~4.27.0 formalization and exact axiom/compatibility audit.

\section{Block Allocations, K\H{o}nig Unpacking, and the \texorpdfstring{$q = 4$}{q = 4} Box-Collapse}\label{sec:alloc-fm}

Throughout, let $\lambda = (s_1^{m_1}, \dots, s_q^{m_q})$ have $q \ge 1$ strictly decreasing block lengths $s_1 > s_2 > \dots > s_q > 0$ and nonnegative integer multiplicities $m_1, \dots, m_q \in \Z_{\ge 0}$. Define the positive \emph{block widths}
\[
  d_q := s_q, \qquad d_u := s_u - s_{u+1} \quad (1 \le u < q), \qquad \text{so that}\quad s_t = \sum_{u=t}^{q} d_u \quad (1 \le t \le q).
\]
Partition $\{1, \dots, s_1\}$ into contiguous blocks $I_1, \dots, I_q$ of sizes $|I_u| = d_u$, ordered from right to left so that $\bigcup_{u=t}^q I_u = \{1, \dots, s_t\}$ for every $t \in \{1, \dots, q\}$. Rows in block $t$ occupy the columns $\bigcup_{u=t}^q I_u$ and must be filled with a permutation of the symbols $\bigcup_{v=t}^q I_v$.

\subsection{Block-allocation equivalence via 3-step K\H{o}nig unpacking}
The equivalence between Latin fillings and block allocations was proved in~\cite[Theorem~13]{AllsopKotlarWanless2025} by embedding into an outline rectangle and invoking Hilton's theorem~\cite{Hilton1980}. We give a short self-contained proof directly from K\H{o}nig's Line-Coloring Theorem~\cite{Konig1916} (which itself follows from Hall's Marriage Theorem~\cite{Hall1935} by peeling maximum-degree matchings, formalized as \leanid{konig_regular} and \leanid{konig_multigraph} in \code{DefinitionsAndUnpacking.lean}).

\begin{theorem}[Block-Allocation Equivalence; \leanid{allocation_implies_latin}]\label{thm:konig-unpack}
Let $q \ge 1$, $d = (d_1, \dots, d_q) \in \Z_{>0}^q$, and $m = (m_1, \dots, m_q) \in \Z_{\ge 0}^q$. The partition $\lambda = (s_1^{m_1}, \dots, s_q^{m_q})$ is Latin if and only if there exist nonnegative integers $X(t, u, v) \in \Z_{\ge 0}$ \textup{(}$1 \le t \le u, v \le q$\textup{)} satisfying
\begin{align}
  \sum_{v=t}^{q} X(t, u, v) &= m_t d_u \quad (1 \le t \le u \le q), &
  \sum_{u=t}^{q} X(t, u, v) &= m_t d_v \quad (1 \le t \le v \le q), \label{eq:alloc-deg} \\
  \sum_{t=1}^{\min(u, v)} X(t, u, v) &\le d_u d_v \quad (1 \le u, v \le q). \label{eq:alloc-cap}
\end{align}
\end{theorem}

\begin{proof}
$(\Rightarrow)$ Given a Latin filling of $\lambda$, let $X(t, u, v)$ count cells in row block $t$ and column block $I_u$ containing a symbol from $I_v$. Each of the $m_t$ rows of block $t$ fills all $d_u$ columns of $I_u$ and uses every one of the $d_v$ symbols of $I_v$ once, giving~\eqref{eq:alloc-deg}. Because no symbol of $I_v$ repeats in any column of $I_u$, at most $|I_u||I_v| = d_u d_v$ cells in columns $I_u$ carry symbols from $I_v$, giving~\eqref{eq:alloc-cap}.

$(\Leftarrow)$ Suppose $X(t, u, v) \in \Z_{\ge 0}$ satisfies~\eqref{eq:alloc-deg}--\eqref{eq:alloc-cap}. We unpack rows, then columns, then individual symbols via three applications of K\H{o}nig's theorem (every finite bipartite multigraph of maximum degree $\Delta$ admits a proper $\Delta$-edge-coloring):
\begin{enumerate}[label=\textbf{\arabic*.}, leftmargin=2.0em]
\item \emph{Unpack rows \textup{(}for each block $t \in \{1, \dots, q\}$\textup{)}.} If $m_t = 0$, there are no rows in block $t$. Otherwise form the bipartite multigraph $G_t$ on parts $U_t = \{t, \dots, q\}$ and $V_t = \{t, \dots, q\}$ with $X(t, u, v)$ parallel edges between $u$ and $v$. By~\eqref{eq:alloc-deg}, $\deg_{G_t}(u) = m_t d_u$ and $\deg_{G_t}(v) = m_t d_v$. Split each $u \in U_t$ into $d_u$ vertices of degree $m_t$ and each $v \in V_t$ into $d_v$ vertices of degree $m_t$ (distributing incident edges greedily, formalized as \leanid{split_vec} and \leanid{bipartite_scale_decomp}). The resulting $m_t$-regular bipartite multigraph admits a proper $m_t$-edge-coloring; each color class $r \in \{1, \dots, m_t\}$ is a perfect matching, yielding counts $x(t, r; u, v) \in \Z_{\ge 0}$ with $\sum_{r=1}^{m_t} x(t, r; u, v) = X(t, u, v)$, $\sum_{v=t}^q x(t, r; u, v) = d_u$, and $\sum_{u=t}^q x(t, r; u, v) = d_v$.
\item \emph{Unpack columns \textup{(}for each column block $u \in \{1, \dots, q\}$\textup{)}.} Form the bipartite multigraph $H_u$ between rows $R_u := \{(t, r) : 1 \le t \le u,\, 1 \le r \le m_t\}$ and symbol blocks $V = \{1, \dots, q\}$, placing $x(t, r; u, v)$ parallel edges between $(t, r)$ and $v$ (for $v \ge t$). Then $\deg_{H_u}(t, r) = d_u$, whereas $\deg_{H_u}(v) = \sum_{t=1}^{\min(u, v)} X(t, u, v) \le d_u d_v$ by~\eqref{eq:alloc-cap}. Splitting each $v \in V$ into $d_v$ copies of degree $\le d_u$ yields a bipartite multigraph of maximum degree $\Delta \le d_u$. A proper $d_u$-edge-coloring indexed by $c \in I_u$ assigns each cell $((t, r), c)$ ($c \in I_u$) a symbol block $v \in \{t, \dots, q\}$ such that symbol block $v$ appears at most $d_v$ times in column $c$ and exactly $x(t, r; u, v)$ times in row $(t, r)$ across $c \in I_u$.
\item \emph{Unpack symbols \textup{(}for each symbol block $v \in \{1, \dots, q\}$\textup{)}.} Form the simple bipartite graph $K_v$ between rows $R_v := \{(t, r) : 1 \le t \le v,\, 1 \le r \le m_t\}$ and columns $C = \{1, \dots, s_1\}$, with an edge between $(t, r)$ and $c$ whenever cell $((t, r), c)$ was assigned symbol block $v$ in Step~2. Every row $(t, r) \in R_v$ has degree $\sum_{u=t}^q x(t, r; u, v) = d_v$, and every column $c \in C$ has degree at most $d_v$. A proper $d_v$-edge-coloring indexed by $k \in I_v$ assigns each cell an individual symbol $k \in I_v$, producing a valid Latin filling of $\lambda$. \qedhere
\end{enumerate}
\end{proof}

\subsection{Middle-layer \texorpdfstring{$S_2$}{S2} box-collapse and bipartite Gale integrality for \texorpdfstring{$q = 4$}{q = 4}}
Now specialize to $q = 4$, with $d = (d_1, d_2, d_3, d_4) \in \Z_{>0}^4$ and $m = (m_1, m_2, m_3, m_4) \in \Z_{\ge 0}^4$. Any Young diagram $\mu$ with at most $4$ distinct positive row lengths admits an exact representation $\mu = (s_1^{m_1}, s_2^{m_2}, s_3^{m_3}, s_4^{m_4})$ with $d_u > 0$ by prepending $4 - q$ dummy top blocks with $d_i = 1$ and $m_i = 0$ (\leanid{exists_block_rep_of_distinctRowLengths_le}); this leaves $\mu$ and its suffix-wideness unchanged, and any allocation on the padded tuple has $X_t \equiv 0$ whenever $m_t = 0$.

Write $X_t$ for the submatrix $(X(t, u, v))_{t \le u, v \le 4}$ and define the aggregated $3 \times 3$ \emph{middle-layer matrix} $S_2$ on $\{2, 3, 4\}^2$:
\[
  S_2(u, v) := \sum_{t=2}^{\min(u, v)} X_t(u, v) \qquad (u, v \in \{2, 3, 4\}).
\]
Its row and column sums are fixed integers:
\[
  r_2 := m_2 d_2, \qquad
  r_3 := (m_2 + m_3) d_3, \qquad
  r_4 := (m_2 + m_3 + m_4) d_4, \qquad
  T := r_2 + r_3 + r_4.
\]
For every pair of subsets $A, B \subseteq \{1, 2, 3, 4\}$, write $A' := A \cap \{2, 3, 4\}$, $B' := B \cap \{2, 3, 4\}$, and define the top-layer Gale cut right-hand side
\begin{equation}\label{eq:gale-rhs}
  G_{A, B} := W_{A, B} + M_{A, B}, \qquad
  W_{A, B} := \sum_{u \in A} \sum_{v \in B} d_u d_v, \qquad
  M_{A, B} := m_1 \sum_{v \notin B} d_v - m_1 \sum_{u \in A} d_u.
\end{equation}
Notice that $M_{A, B} = m_1 s_1 - m_1 \sum_{u \in A} d_u - m_1 \sum_{v \in B} d_v = M_{B, A}$ and $W_{A, B} = W_{B, A}$, hence $G_{A, B} = G_{B, A}$.

We recall Gale's Feasibility Theorem~\cite{Gale1957} for bipartite networks with integer demands $a_u, b_v \in \Z_{\ge 0}$ ($\sum_u a_u = \sum_v b_v$) and integer edge capacities $c_{uv} \in \Z_{\ge 0}$: there exists an integer matrix $Y \in \Z_{\ge 0}$ with $Y_{uv} \le c_{uv}$, row sums $a_u$, and column sums $b_v$ if and only if
\begin{equation}\label{eq:gale-cond}
  \sum_{u \in A} a_u \le \sum_{u \in A,\, v \in B} c_{uv} + \sum_{v \notin B} b_v \qquad \text{for all } A, B.
\end{equation}
In Lean~4 (\leanid{gale_feasibility_nat} in \code{BoxCollapseAndFlow.lean}), we prove~\eqref{eq:gale-cond} directly from scratch via maximal sub-flows and minimum-length augmenting paths, with zero external library assumptions.

\begin{theorem}[$q = 4$ $S_2$ Box-Collapse and Exact Integrality; \leanid{box_collapse_q4}]\label{thm:box-collapse}
Let $d \in \Z_{>0}^4$ and $m \in \Z_{\ge 0}^4$. Define for each $u, v \in \{2, 3, 4\}$ the exact integer lower and upper box bounds $L_{uv}, U_{uv} \in \Z$ by taking $U_{uv}$ to be the minimum of:
\begin{itemize}[leftmargin=1.8em]
\item the capacity bound $d_u d_v$;
\item the below-layer bounds $m_2 d_3$ \textup{(}for $(u, v) \in \{(2,3),(3,2)\}$\textup{)} and $m_2 d_4$ \textup{(}for $(u, v) \in \{(2,4),(4,2)\}$\textup{)};
\item all \code{ab11} Gale cuts $G_{A, B}$ with $A' = \{u\},\, B' = \{v\}$;
\item all \code{ab22} Gale cuts $G_{A, B} - T + r_u + r_v$ with $A' = \{2,3,4\} \setminus \{u\},\, B' = \{2,3,4\} \setminus \{v\}$;
\end{itemize}
and taking $-L_{uv}$ to be the minimum of:
\begin{itemize}[leftmargin=1.8em]
\item the nonnegativity bound $0$;
\item the negated below-layer bounds $-m_4 d_4$ and $-m_4 d_4 - m_3(d_4 - d_3)$ \textup{(}for $(u, v) = (4, 4)$\textup{)}, and $-m_3(d_3 - d_4)$ \textup{(}for $(u, v) = (3, 3)$\textup{)};
\item all \code{ab12} cuts $G_{A, B} - r_u$ with $A' = \{u\},\, B' = \{2,3,4\} \setminus \{v\}$;
\item all \code{ab21} cuts $G_{A, B} - r_v$ with $A' = \{2,3,4\} \setminus \{u\},\, B' = \{v\}$.
\end{itemize}
Define the $3 \times 3$ box-constrained transportation polytope
\[
  \mathcal{B}_4(d, m) := \left\{ S_2 \in \R^{\{2,3,4\}^2} : \sum_{v=2}^{4} S_2(u, v) = r_u,\;\; \sum_{u=2}^{4} S_2(u, v) = r_v,\;\; L_{uv} \le S_2(u, v) \le U_{uv} \right\}.
\]
Then:
\begin{enumerate}[label=\textup{(\roman*)}, leftmargin=2.2em, topsep=2pt, itemsep=1pt]
\item \textup{(Symmetry)} $L_{uv} = L_{vu}$ and $U_{uv} = U_{vu}$ for all $u, v \in \{2, 3, 4\}$.
\item \textup{(Exact $S_2$ collapse)} A matrix $S_2 \in \Z^{\{2,3,4\}^2}$ with row and column sums $(r_2, r_3, r_4)$ extends to an integer allocation $(X_1, X_2, X_3, X_4)$ satisfying~\eqref{eq:alloc-deg}--\eqref{eq:alloc-cap} if and only if $S_2 \in \mathcal{B}_4(d, m)$ and all $112$ \emph{constant $X_1$ Gale cuts} hold:
\begin{align}
  0 &\le G_{A, B} && \text{whenever } |A'| = 0 \text{ or } |B'| = 0, \label{eq:const-0} \\
  \sum_{v \in B'} r_v &\le G_{A, B} \;\;\text{if } |A'| = 3, &
  \sum_{u \in A'} r_u &\le G_{A, B} \;\;\text{if } |B'| = 3. \label{eq:const-3}
\end{align}
\item \textup{(Exact integrality)} If~\eqref{eq:const-0}--\eqref{eq:const-3} hold and $\mathcal{B}_4(d, m) \neq \emptyset$ over $\Q$ \textup{(}or $\R$\textup{)}, then $\mathcal{B}_4(d, m) \cap \Z^{\{2,3,4\}^2} \neq \emptyset$, and hence an \emph{integer} allocation $(X_1, X_2, X_3, X_4)$ exists.
\end{enumerate}
\end{theorem}

\begin{proof}
(i) Since $G_{A, B} = G_{B, A}$, swapping $(A, B) \leftrightarrow (B, A)$ bijectively maps the defining \code{ab11} and \code{ab22} sets of $(u, v)$ onto those of $(v, u)$, and exchanges the \code{ab12} set of $(u, v)$ with the \code{ab21} set of $(v, u)$. The capacity and below-layer lists are manifestly symmetric, so $L_{uv} = L_{vu}$ and $U_{uv} = U_{vu}$.

(ii) \emph{Below-layer decomposition \textup{(}$X_2, X_3, X_4$ from $S_2$\textup{)}.} Necessarily $X_4(4, 4) = m_4 d_4$. On $\{3, 4\}^2$, parameterize $X_3$ by the single scalar $z := X_3(4, 4)$, so $X_3(3, 4) = X_3(4, 3) = m_3 d_4 - z$ and $X_3(3, 3) = m_3(d_3 - d_4) + z$. Then $X_2 := S_2 - X_3 - X_4$ automatically has row and column sums $m_2 d_u$ on $\{2, 3, 4\}$. Nonnegativity of $X_3$ and $X_2$ is equivalent to $S_2 \ge 0$ together with
\begin{gather*}
  z \ge \max\!\bigl(0,\; m_3(d_4 - d_3),\; m_3 d_4 - S_2(3, 4),\; m_3 d_4 - S_2(4, 3)\bigr), \\
  z \le \min\!\bigl(m_3 d_4,\; S_2(3, 3) - m_3(d_3 - d_4),\; S_2(4, 4) - m_4 d_4\bigr).
\end{gather*}
When $S_2$ is integral, every bound is an integer, so an integer $z$ exists iff each of the $4 \times 3 = 12$ lower-versus-upper inequalities holds: two are constant tautologies ($0 \le m_3 d_4$ and $m_3(d_4 - d_3) \le m_3 d_4$); three reduce to $S_2 \ge 0$ ($S_2(3,3), S_2(3,4), S_2(4,3) \ge 0$); three are direct single-entry lower bounds ($S_2(4,4) \ge m_4 d_4$, $S_2(4,4) \ge m_4 d_4 + m_3(d_4 - d_3)$, $S_2(3,3) \ge m_3(d_3 - d_4)$); and the remaining four couple two entries in one row or column of $S_2$ and collapse via $r_3, r_4$ to single-entry upper bounds:
\begin{align*}
  S_2(3,3) + S_2(3,4) &\ge m_3 d_3 & &\iff & S_2(3,2) &\le m_2 d_3, \\
  S_2(3,3) + S_2(4,3) &\ge m_3 d_3 & &\iff & S_2(2,3) &\le m_2 d_3, \\
  S_2(3,4) + S_2(4,4) &\ge (m_3 + m_4) d_4 & &\iff & S_2(2,4) &\le m_2 d_4, \\
  S_2(4,3) + S_2(4,4) &\ge (m_3 + m_4) d_4 & &\iff & S_2(4,2) &\le m_2 d_4.
\end{align*}

\emph{Above-layer compatibility \textup{(}$X_1$ from $S_2$\textup{)}.} Given $S_2 \in \Z_{\ge 0}^{\{2,3,4\}^2}$ with $S_2(u, v) \le d_u d_v$, extend $S_2$ by $0$ when $u = 1$ or $v = 1$ and set integer capacities $c_{uv} := d_u d_v - S_2(u, v) \ge 0$. By Gale's Feasibility Theorem~\eqref{eq:gale-cond} with $a_u = b_u = m_1 d_u$, an integer $X_1 \in \Z_{\ge 0}^{4 \times 4}$ exists iff $\sum_{u \in A',\, v \in B'} S_2(u, v) \le G_{A, B}$ for all $A, B \subseteq \{1, 2, 3, 4\}$. Because $|A'|, |B'| \in \{0, 1, 2, 3\}$, all $256$ cuts partition exhaustively by $(|A'|, |B'|)$:
\begin{itemize}[leftmargin=1.8em]
\item $|A'| \in \{0, 3\}$ or $|B'| \in \{0, 3\}$ ($112$ pairs): the left-hand side depends only on $r_2, r_3, r_4$, giving~\eqref{eq:const-0}--\eqref{eq:const-3}.
\item $|A'| = 1, |B'| = 1$ ($A' = \{u\}, B' = \{v\}$, $36$ pairs): single-entry upper bound $S_2(u, v) \le G_{A, B}$ (\code{ab11}).
\item $|A'| = 1, |B'| = 2$ ($A' = \{u\}, B' = \{2,3,4\} \setminus \{v\}$, $36$ pairs): $\sum S_2 = r_u - S_2(u, v)$, giving $-S_2(u, v) \le G_{A, B} - r_u$ (\code{ab12}).
\item $|A'| = 2, |B'| = 1$ ($A' = \{2,3,4\} \setminus \{u\}, B' = \{v\}$, $36$ pairs): $\sum S_2 = r_v - S_2(u, v)$, giving $-S_2(u, v) \le G_{A, B} - r_v$ (\code{ab21}).
\item $|A'| = 2, |B'| = 2$ ($A' = \{2,3,4\} \setminus \{u\}, B' = \{2,3,4\} \setminus \{v\}$, $36$ pairs): by inclusion--exclusion on row and column sums, $\sum_{i \neq u,\, j \neq v} S_2(i, j) = T - r_u - r_v + S_2(u, v)$, giving $S_2(u, v) \le G_{A, B} - T + r_u + r_v$ (\code{ab22}).
\end{itemize}
Collecting all upper and lower constraints yields $S_2 \in \mathcal{B}_4(d, m)$.

(iii) Suppose $S_2^{\ast} \in \mathcal{B}_4(d, m)$ is any real (or rational) feasible matrix. Shift coordinates by $Y_{uv} := S_2(u, v) - L_{uv}$. Since $S_2^{\ast}$ exists, $a'_u := r_u - \sum_{v=2}^4 L_{uv} \ge 0$, $b'_v := r_v - \sum_{u=2}^4 L_{uv} \ge 0$, and $c'_{uv} := U_{uv} - L_{uv} \ge 0$ are all nonnegative integers with $\sum_u a'_u = \sum_v b'_v$. Moreover, for any $A, B \subseteq \{2, 3, 4\}$, summing $Y^{\ast}_{uv} := S_2^{\ast}(u, v) - L_{uv} \in [0, c'_{uv}]$ over $A \times B$ and $A \times B^c$ directly verifies Gale's cut condition
\[
  \sum_{u \in A} a'_u
  = \sum_{u \in A,\, v \in B} Y^{\ast}_{uv} + \sum_{u \in A,\, v \notin B} Y^{\ast}_{uv}
  \le \sum_{u \in A,\, v \in B} c'_{uv} + \sum_{v \notin B} b'_v.
\]
Hence by integral Gale feasibility (\leanid{gale_feasibility_nat}, proved as \leanid{box_transport_int_of_rat} without requiring any general total-unimodularity library---though it is classically equivalent to total unimodularity of the $K_{3,3}$ node-arc incidence matrix), there exists an \emph{integer} matrix $Y \in \Z_{\ge 0}^{\{2,3,4\}^2}$ with $Y_{uv} \le c'_{uv}$ and row/column sums $a'_u, b'_v$. Setting $S_2(u, v) := L_{uv} + Y_{uv}$ produces $S_2 \in \mathcal{B}_4(d, m) \cap \Z^{\{2,3,4\}^2}$, and (ii) lifts $S_2$ to an integer allocation $(X_1, X_2, X_3, X_4)$.
\end{proof}

\subsection{Exact Fourier--Motzkin reduction to the 24 symmetric Hoffman inequalities}
Let $\mathcal{B}_4^{\mathrm{sym}}(d, m) := \{S_2 \in \mathcal{B}_4(d, m) : S_2 = S_2^T\}$. Because $L_{uv} = L_{vu}$ and $U_{uv} = U_{vu}$, averaging $S_2 \mapsto \frac{1}{2}(S_2 + S_2^T)$ shows that $\mathcal{B}_4(d, m) \neq \emptyset \iff \mathcal{B}_4^{\mathrm{sym}}(d, m) \neq \emptyset$ over $\Q$ (and $\R$). Crucially, symmetrization is used \emph{only} to establish rational non-emptiness of $\mathcal{B}_4(d, m)$; Theorem~\ref{thm:box-collapse}(iii) then extracts an integral point from the \emph{unsymmetrized} polytope $\mathcal{B}_4(d, m)$ (an integer symmetric solution need not exist, since $S_2^{\mathrm{sym}}$ may have half-integer entries!).

\begin{theorem}[Exact Fourier--Motzkin Reduction to $H_{24}$; \leanid{fourier_motzkin_H24}, \leanid{H24_necessary}]\label{thm:fm-h24}
For any symmetric rational \textup{(}or real\textup{)} bounds $L_{uv} = L_{vu}$, $U_{uv} = U_{vu}$ \textup{(}$u, v \in \{2, 3, 4\}$\textup{)} and targets $r_2, r_3, r_4$, the symmetric polytope $\mathcal{B}_4^{\mathrm{sym}}$ is nonempty if and only if the following $24$ symmetric Hoffman inequalities~\cite{Hoffman1960}, denoted $H_{24}$, hold:
\begin{enumerate}[label=\textup{(\arabic*)}, leftmargin=2.2em]
\item \emph{$6$ box inequalities} \textup{(}$2 \le u \le v \le 4$\textup{)}: $\code{box}_{uv} :\; U_{uv} - L_{uv} \ge 0$.
\item \emph{$6$ row inequalities} \textup{(}$u \in \{2, 3, 4\}$\textup{)}:
  $\code{rowU}_u :\; \sum_{v=2}^{4} U_{uv} - r_u \ge 0$ and $\code{rowL}_u :\; r_u - \sum_{v=2}^{4} L_{uv} \ge 0$.
\item \emph{$6$ $2 \times 2$ square inequalities} \textup{(}each $u \in \{2, 3, 4\}$, $\{v, w\} = \{2, 3, 4\} \setminus \{u\}$\textup{)}:
\[
  \code{sq2}_u :\; U_{vv} + 2 U_{vw} + U_{ww} - L_{uu} - (r_v + r_w - r_u) \ge 0,
  \qquad
  \code{sq1}_u :\; U_{uu} - (L_{vv} + 2 L_{vw} + L_{ww}) - (r_u - r_v - r_w) \ge 0.
\]
\item \emph{$6$ off-diagonal inequalities} \textup{(}ordered pairs $u \neq v \in \{2, 3, 4\}$, $w$ the third index\textup{)}:
\[
  \code{off}_{u, v} :\; (U_{uu} + U_{uw}) - (L_{vv} + L_{vw}) - (r_u - r_v) \ge 0.
\]
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{Necessity} (\leanid{H24_necessary}): For any feasible $S_2 \in \mathcal{B}_4$, each inequality in $H_{24}$ follows directly by bounding entries of $S_2$ using $L_{uv} \le S_2(u, v) \le U_{uv}$ and the row/column identities $\sum_v S_2(u, v) = \sum_v S_2(v, u) = r_u$ (for instance, in $\code{sq2}_u$, $r_v + r_w - r_u = S_2(v,v) + S_2(v,w) + S_2(w,v) + S_2(w,w) - S_2(u,u) \le U_{vv} + 2 U_{vw} + U_{ww} - L_{uu}$).

\emph{Sufficiency} (\leanid{fourier_motzkin_H24}): Parameterize a symmetric $S_2$ with row/column sums $(r_2, r_3, r_4)$ by $(a, b, c) := (S_2(3, 3), S_2(3, 4), S_2(4, 4))$, so that $S_2(2, 3) = S_2(3, 2) = r_3 - a - b$, $S_2(2, 4) = S_2(4, 2) = r_4 - b - c$, and $S_2(2, 2) = r_2 - r_3 - r_4 + a + 2b + c$. For fixed $b$, the box constraints require
\[
  a \in [a_{\mathrm{lo}}, a_{\mathrm{hi}}], \qquad
  c \in [c_{\mathrm{lo}}, c_{\mathrm{hi}}], \qquad
  a + c \in [s_{\mathrm{lo}}, s_{\mathrm{hi}}],
\]
where $a_{\mathrm{lo}} = \max(L_{33}, r_3 - U_{23} - b)$, $a_{\mathrm{hi}} = \min(U_{33}, r_3 - L_{23} - b)$, $c_{\mathrm{lo}} = \max(L_{44}, r_4 - U_{24} - b)$, $c_{\mathrm{hi}} = \min(U_{44}, r_4 - L_{24} - b)$, $s_{\mathrm{lo}} = L_{22} - r_2 + r_3 + r_4 - 2b$, and $s_{\mathrm{hi}} = U_{22} - r_2 + r_3 + r_4 - 2b$. A pair $(a, c)$ exists for fixed $b$ iff $a_{\mathrm{lo}} \le a_{\mathrm{hi}}$, $c_{\mathrm{lo}} \le c_{\mathrm{hi}}$, $s_{\mathrm{lo}} \le s_{\mathrm{hi}}$, $a_{\mathrm{lo}} + c_{\mathrm{lo}} \le s_{\mathrm{hi}}$, and $s_{\mathrm{lo}} \le a_{\mathrm{hi}} + c_{\mathrm{hi}}$ (explicitly witnessed by $\mathrm{sum}_{ac} := \max(a_{\mathrm{lo}} + c_{\mathrm{lo}}, s_{\mathrm{lo}})$, $a := \min(a_{\mathrm{hi}}, \mathrm{sum}_{ac} - c_{\mathrm{lo}})$, $c := \mathrm{sum}_{ac} - a$). Expanding these bounds yields seven $b$-independent inequalities ($\code{box}_{22}, \code{box}_{23}, \code{box}_{24}, \code{box}_{33}, \code{box}_{44}, \code{rowU}_2, \code{rowL}_2$, all in $H_{24}$) plus six lower bounds $L_B^{(1)}, \dots, L_B^{(6)}$ and six upper bounds $U_B^{(1)}, \dots, U_B^{(6)}$ on $b$:
\begin{align*}
  L_B &= \Bigl(L_{34},\; r_3 - U_{23} - U_{33},\; r_4 - U_{24} - U_{44},\; L_{22} - r_2 + r_3 + L_{24} - U_{33}, \\
      &\qquad L_{22} - r_2 + r_4 + L_{23} - U_{44},\; \tfrac{1}{2}(L_{22} - r_2 + r_3 + r_4 - U_{33} - U_{44})\Bigr), \\
  U_B &= \Bigl(U_{34},\; r_3 - L_{23} - L_{33},\; r_4 - L_{24} - L_{44},\; U_{22} - r_2 + r_3 + U_{24} - L_{33}, \\
      &\qquad U_{22} - r_2 + r_4 + U_{23} - L_{44},\; \tfrac{1}{2}(U_{22} - r_2 + r_3 + r_4 - L_{33} - L_{44})\Bigr).
\end{align*}
Every single one of the $36$ differences $U_B^{(j)} - L_B^{(i)}$ ($1 \le i, j \le 6$) is an exact $\{0, \frac{1}{2}, 1\}$-linear combination of $H_{24}$ (verified both symbolically in Part~1 of \filepath{anc/verify_wide_q4_exact.py} with $\max\text{den} = 2$ and constructively via \code{linarith} in \code{FourierMotzkinH24.lean} lines~75--110). Choosing $b := \max_{1 \le i \le 6} L_B^{(i)}$ therefore yields a valid symmetric rational matrix $S_2 \in \mathcal{B}_4^{\mathrm{sym}}$.
\end{proof}

\begin{remark}[Indexing convention across paper, Python, and Lean~4]\label{rem:indexing}
Throughout this paper, the $q = 4$ blocks are $1$-indexed $\{1, 2, 3, 4\}$ so the middle layer $S_2$ lives on $\{2, 3, 4\}^2$. In \filepath{anc/verify_wide_q4_exact.py}, the four blocks are $0$-indexed $\{0, 1, 2, 3\}$ so the $24$ Hoffman families carry indices $\{1, 2, 3\}$ (\code{box\_11}--\code{box\_33}, \code{sq2\_1}--\code{sq2\_3}, \code{off\_1\_2}--\code{off\_3\_2}). In \code{FourierMotzkinH24.lean} and \code{CertSoundness.lean}, $S_2$ is indexed by \code{Fin 3} $\{0, 1, 2\}$ (\code{box\_00}--\code{box\_22}, \code{sq2\_0}--\code{sq2\_2}, \code{off\_0\_1}--\code{off\_2\_1}). The correspondence $(2, 3, 4)_{\text{paper}} \leftrightarrow (1, 2, 3)_{\text{Python}} \leftrightarrow (0, 1, 2)_{\text{Lean}}$ is exact throughout.
\end{remark}

\section{Universal \texorpdfstring{$0$--$1$}{0-1} Dual Collapse and an Analytic Proof of \texorpdfstring{$q \le 3$}{q <= 3}}\label{sec:dual-collapse}

For any $s > 0$ and $a, b \ge 0$, define the continuous two-variable \emph{rectangle kernel}
\begin{equation}\label{eq:rect-g}
  g_s(a, b) := \max\!\bigl(0,\; \min(a, s) + \min(b, s) - s\bigr).
\end{equation}
Notice that $g_s(a, b) = g_s(b, a) \ge 0$, $g_s$ is weakly increasing in $a$ and $b$, and when $a, b \le s$ it simplifies to $\max(0, a + b - s)$.

\subsection{Continuous rectangle-wideness for all \texorpdfstring{$q \ge 1$}{q >= 1}}

\begin{theorem}[Suffix-Wide Implies Continuous Rectangle-Wide; \leanid{suffixWide_implies_rectWide}]\label{thm:rect-wide}
Let $\lambda = (s_1^{m_1}, \dots, s_q^{m_q})$ be any suffix-wide integer partition \textup{(}$s_1 > \dots > s_q > 0$, $m_t \in \Z_{\ge 0}$\textup{)}. Then for \emph{every} pair of real \textup{(}or rational\textup{)} numbers $a, b \ge 0$,
\begin{equation}\label{eq:rect-wide}
  \sum_{t=1}^{q} m_t\, g_{s_t}(a, b) \le a b.
\end{equation}
\end{theorem}

\begin{proof}
By symmetry of $g_s(a, b)$ and $ab$, assume $0 \le a \le b$. If $a + b = 0$, both sides vanish. Otherwise let $\mu$ be the suffix subpartition of $\lambda$ consisting of all rows of length strictly less than $a + b$ (equivalently $\le \lceil a + b \rceil - 1$). For any partition $\nu$, define its piecewise-linear cumulative profile (\leanid{diagProf}) for $x \ge 0$ by
\[
  P_\nu(x) := \sum_{i=1}^{\lfloor x \rfloor} \nu_i + (x - \lfloor x \rfloor)\,\nu_{\lfloor x \rfloor + 1}.
\]
Because $\mu \trianglerighteq \mu'$ means $P_\mu(k) \ge P_{\mu'}(k)$ for every $k \in \Z_{\ge 0}$ and both profiles are affine on each unit interval $[k, k + 1]$, linear interpolation yields $P_\mu(x) \ge P_{\mu'}(x)$ for all $x \ge 0$. Furthermore, because every part $\mu_i$ is an integer, double-counting cells in the first $k$ columns gives $P_{\mu'}(k) = \sum_{i=1}^{\ell(\mu)} \min(k, \mu_i)$ for every $k \in \Z_{\ge 0}$, and piecewise-affine interpolation preserves $P_{\mu'}(x) = \sum_{i=1}^{\ell(\mu)} \min(x, \mu_i)$ for all $x \ge 0$.

Every row of $\lambda$ outside $\mu$ has $\lambda_i \ge a + b$, so $g_{\lambda_i}(a, b) = 0$; every row $\mu_i$ of $\mu$ satisfies $\mu_i < a + b$, so $\min(a, \mu_i) + \min(b, \mu_i) - \mu_i \ge 0$. Let $R := |\{i : \mu_i > b\}| \in \Z_{\ge 0}$; these are the first $R$ rows of $\mu$, so $|\mu| - P_{\mu'}(b) = \sum_{i=1}^R (\mu_i - b) = P_\mu(R) - R b$. Therefore
\begin{align*}
  \sum_{t=1}^{q} m_t\, g_{s_t}(a, b)
  &= \sum_{i=1}^{\ell(\mu)} \bigl(\min(a, \mu_i) + \min(b, \mu_i) - \mu_i\bigr)
  = P_{\mu'}(a) + P_{\mu'}(b) - |\mu| \\
  &= R b + P_{\mu'}(a) - P_\mu(R)
  \le R b + P_\mu(a) - P_\mu(R).
\end{align*}
Now compare $R$ and $a$:
\begin{itemize}[leftmargin=1.8em]
\item If $R \le a$: on $(R, \infty)$ every slope $\mu_i$ of $P_\mu$ satisfies $\mu_i \le \mu_{R+1} \le b$, so $P_\mu(a) - P_\mu(R) \le (a - R) b$.
\item If $R > a$: on $(0, R)$ every slope $\mu_i$ of $P_\mu$ satisfies $\mu_i \ge \mu_R > b$, so $P_\mu(R) - P_\mu(a) \ge (R - a) b$, i.e., $P_\mu(a) - P_\mu(R) \le (a - R) b$.
\end{itemize}
In both cases $\sum_{t=1}^q m_t g_{s_t}(a, b) \le R b + (a - R) b = a b$.
\end{proof}

\subsection{Universal \texorpdfstring{$0$--$1$}{0-1} Dual Collapse for all \texorpdfstring{$q \ge 1$}{q >= 1}}
For any $q \ge 1$, $d \in \R_{>0}^q$ ($s_t = \sum_{u=t}^q d_u$), and any $0$--$1$ matrix $E \in \{0, 1\}^{q \times q}$, define the $t$-th optimal-transport dual functional and weighted area:
\[
  \OT_t(E) := \max\Bigl\{\sum_{u=t}^{q} (\alpha_u + \beta_u) d_u : \alpha_u + \beta_v \le E_{uv}\;\;\forall\, u, v \ge t\Bigr\}
  = \min_{\substack{Y \ge 0 \\ \text{row } u = d_u,\; \text{col } v = d_v}} \sum_{u, v = t}^{q} E_{uv} Y_{uv},
\]
and $\Area(E) := \sum_{u, v = 1}^q E_{uv} d_u d_v$. Write $d(A) := \sum_{u \in A} d_u$ for $A \subseteq \{1, \dots, q\}$.

\begin{theorem}[Universal $0$--$1$ Dual Collapse; rational explicit-rectangle form in \leanid{dual_collapse_01}]\label{thm:dual-collapse}
For \emph{every} $q \ge 1$, $d \in \R_{>0}^q$, $m \in \R_{\ge 0}^q$, and $0$--$1$ matrix $E \in \{0, 1\}^{q \times q}$,
\begin{equation}\label{eq:dual-collapse}
  \sum_{t=1}^{q} m_t\, \OT_t(E) - \Area(E)
  \le \max_{a, b \in [0, s_1]} \left(\sum_{t=1}^{q} m_t\, g_{s_t}(a, b) - a b\right).
\end{equation}
In particular, by Theorem~\ref{thm:rect-wide}, for \emph{every} suffix-wide integer partition $\lambda$ \textup{(}of arbitrary $q \ge 1$\textup{)} and \emph{every} $E \in \{0, 1\}^{q \times q}$,
\begin{equation}\label{eq:dual-collapse-wide}
  \sum_{t=1}^{q} m_t\, \OT_t(E) \le \Area(E).
\end{equation}
\end{theorem}

\begin{proof}
\emph{Step~1 \textup{(}Single-rectangle characterization of $\OT_t(E)$\textup{)}.} Writing $\OT_t(E) = s_t - \max\{\sum_{u,v \ge t} (1 - E_{uv}) Y_{uv}\}$, consider the bipartite flow network on $\{t,\dots,q\} \times \{t,\dots,q\}$ with source-to-row capacities $d_u$, column-to-sink capacities $d_v$, and infinite-capacity edges on the zero-cost pairs $\{E_{uv} = 0\}$. Let $F$ be a \emph{maximum} zero-cost flow in this network, of value $V \le s_t$, with residual supplies $r^{\mathrm{rem}}_u := d_u - \sum_v F_{uv} \ge 0$ and $c^{\mathrm{rem}}_v := d_v - \sum_u F_{uv} \ge 0$ summing to $R := s_t - V \ge 0$. If $R = 0$, $F$ already has cost $0$; if $R > 0$, maximality of $F$ implies that no residual positive pair $(u, v)$ with $r^{\mathrm{rem}}_u > 0$ and $c^{\mathrm{rem}}_v > 0$ can lie on $\{E = 0\}$ (otherwise increasing $F_{uv}$ by $\min(r^{\mathrm{rem}}_u, c^{\mathrm{rem}}_v) > 0$ would strictly enlarge the flow), so every such pair satisfies $E_{uv} = 1$, and adding $r^{\mathrm{rem}}_u c^{\mathrm{rem}}_v / R$ completes $F$ to a feasible transportation matrix of cost $R = s_t - V$. Conversely, restricting any feasible transportation matrix $Y$ to $\{E = 0\}$ yields a valid flow of value $s_t - \sum E_{uv} Y_{uv} \le V$; hence $\OT_t(E) = s_t - V$. By Max-Flow Min-Cut, a finite cut $(S, T)$ (with rows $S$ on the source side and columns $T$ on the sink side) satisfies $S \times T \subseteq \{E = 1\}|_{\{t,\dots,q\}^2}$ and has capacity $(s_t - d(S)) + (s_t - d(T)) = 2 s_t - d(S) - d(T)$. Thus
\begin{equation}\label{eq:ot-rect}
  \OT_t(E) = \max_{\substack{A_t, B_t \subseteq \{t,\dots,q\} \\ A_t \times B_t \subseteq \{E = 1\}}} \max\bigl(0,\; d(A_t) + d(B_t) - s_t\bigr) \ge 0.
\end{equation}
Conversely, for any sub-rectangle $A_t \times B_t \subseteq \{E = 1\}|_{\{t,\dots,q\}^2}$, setting $\alpha_u = \one_{u \in A_t}$ and $\beta_v = \one_{v \in B_t} - 1$ satisfies $\alpha_u + \beta_v \le E_{uv}$ and certifies $\sum_{u=t}^q (\one_{u \in A_t} + \one_{u \in B_t} - 1) d_u \le \OT_t(E)$.

\emph{Step~2 \textup{(}Fubini layer-cake rearrangement $E \to Y$\textup{)}.} For each $t \in \{1, \dots, q\}$, pick an optimal rectangle $A_t \times B_t \subseteq \{E = 1\}|_{\{t,\dots,q\}^2}$ attaining~\eqref{eq:ot-rect} (taking $\emptyset \times \emptyset$ if $\OT_t(E) = 0$) and set $a_t := d(A_t) \in [0, s_t]$, $b_t := d(B_t) \in [0, s_t]$. Geometrically, partition $[0, s_1]$ into intervals of lengths $d_1, \dots, d_q$, realizing $E$ as a measurable set $\mathcal{E} \subseteq [0, s_1]^2$ containing $E_0 := \bigcup_{t=1}^q (X_t \times Y_t)$ with Lebesgue measures $\mu(X_t) = a_t$ and $\mu(Y_t) = b_t$. Define the continuous Young diagram (Pareto staircase)
\[
  Y := \bigcup_{t=1}^{q} \bigl([0, a_t] \times [0, b_t]\bigr) \subseteq [0, s_1]^2.
\]
Let $f(x) := \mu(\{y : (x, y) \in E_0\})$. For every $h > 0$ and every $t$ with $b_t \ge h$, any $x \in X_t$ satisfies $f(x) \ge \mu(Y_t) = b_t \ge h$, so $\{x : f(x) \ge h\} \supseteq \bigcup_{t : b_t \ge h} X_t$ and hence $\mu(\{x : f(x) \ge h\}) \ge \max_{t : b_t \ge h} a_t$. Integrating over $h > 0$ by Fubini's theorem gives
\[
  \Area(E) \ge \Area(E_0) = \int_0^\infty \mu(\{x : f(x) \ge h\})\, dh \ge \int_0^\infty \Bigl(\max_{t : b_t \ge h} a_t\Bigr)\, dh = \Area(Y).
\]
Writing $G_s(Y) := \max_{(a, b) \in Y} g_s(a, b)$, each $(a_t, b_t) \in Y$ with $a_t, b_t \le s_t$ satisfies $\OT_t(E) = g_{s_t}(a_t, b_t) \le G_{s_t}(Y)$, whence
\[
  \sum_{t=1}^{q} m_t\, \OT_t(E) - \Area(E) \le \sum_{t=1}^{q} m_t\, G_{s_t}(Y) - \Area(Y).
\]

\emph{Step~3 \textup{(}Convex-hull corner elimination on $Y$\textup{)}.} Let $Y$ have $p$ Pareto outer corners $(A_1, B_1), \dots, (A_p, B_p)$ with widths $0 < A_1 < \dots < A_p \le s_1$ and heights $s_1 \ge B_1 > \dots > B_p > 0$. By monotonicity of $g_s$, $G_s(Y) = \max_{1 \le i \le p} g_s(A_i, B_i)$. We prove by induction on $p$ that
\[
  \sum_{t=1}^{q} m_t G_{s_t}(Y) - \Area(Y)
  \le \max_{a, b \in [0, s_1]} \left(\sum_{t=1}^{q} m_t g_{s_t}(a, b) - a b\right).
\]
The cases $p = 0$ (empty $Y$) and $p = 1$ (single rectangle $[0, A_1] \times [0, B_1]$) are immediate.

For $p \ge 2$, because $A_1 \le A_{p-1}$ and $B_p \le B_2$, we cannot have both $B_2 < A_1$ and $A_{p-1} < B_p$; hence $A_1 \le B_2$ or $B_p \le A_{p-1}$. By transpose symmetry $(x, y) \leftrightarrow (y, x)$ (which preserves $\Area(Y)$ and every $g_s$ while swapping the two inequalities), assume $A_1 \le B_2$. Form two $(p - 1)$-corner staircases $Y^-, Y^+ \subseteq [0, s_1]^2$:
\begin{itemize}[leftmargin=1.8em]
\item $Y^-$ deletes corner $1$: corners $(A_2, B_2), (A_3, B_3), \dots, (A_p, B_p)$, area $\Area(Y^-) = \Area(Y) - A_1(B_1 - B_2)$;
\item $Y^+$ extends corner $1$ to width $A_2$: corners $(A_2, B_1), (A_3, B_3), \dots, (A_p, B_p)$, area $\Area(Y^+) = \Area(Y) + (A_2 - A_1)(B_1 - B_2)$.
\end{itemize}
Set $\theta := A_1 / A_2 \in (0, 1)$. Then $\theta \Area(Y^+) + (1 - \theta) \Area(Y^-) = \Area(Y)$ identically. We verify that for \emph{every} $s > 0$,
\begin{equation}\label{eq:corner-conv}
  G_s(Y) \le \theta\, G_s(Y^+) + (1 - \theta)\, G_s(Y^-).
\end{equation}
If $G_s(Y) = g_s(A_i, B_i)$ for some $i \ge 2$, then $(A_i, B_i) \in Y^- \cap Y^+$ (as $B_2 < B_1$), so both $G_s(Y^+)$ and $G_s(Y^-)$ are at least $G_s(Y)$. Otherwise $G_s(Y) = g_s(A_1, B_1)$, and it suffices to verify $g_s(A_1, B_1) \le \theta g_s(A_2, B_1) + (1 - \theta) g_s(A_2, B_2)$ using $0 < A_1 < A_2$ and $A_1 \le B_2 < B_1$:
\begin{enumerate}[label=\textup{(\arabic*)}, leftmargin=2.2em]
\item $s \le A_1$: all coordinates are $\ge s$, so $g_s(A_1, B_1) = g_s(A_2, B_1) = g_s(A_2, B_2) = s$.
\item $A_1 < s \le B_2$: $g_s(A_1, B_1) = A_1 < \min(A_2, s) = g_s(A_2, B_1) = g_s(A_2, B_2)$.
\item $B_2 < s \le B_1$: $g_s(A_1, B_1) = A_1$. If $s \ge A_2$, then $\theta g_s(A_2, B_1) = \frac{A_1}{A_2} A_2 = A_1$ and $(1 - \theta) g_s(A_2, B_2) \ge 0$; if $s < A_2$, then $g_s(A_2, B_1) = s > B_2 \ge A_1$ and $g_s(A_2, B_2) = B_2 \ge A_1$.
\item $s > B_1$: if $A_1 + B_1 \le s$, the left-hand side is $0$. Assume $s < A_1 + B_1$, so $g_s(A_1, B_1) = A_1 + B_1 - s < A_1 \le B_2$. If $s < A_2$, then $g_s(A_2, B_1) = B_1 > B_2$ and $g_s(A_2, B_2) = B_2 > A_1 + B_1 - s$; if $s \ge A_2$, then since $B_1 - s < 0$ and $\theta \in (0, 1)$, $\theta g_s(A_2, B_1) = \theta(A_2 + B_1 - s) = A_1 + \theta(B_1 - s) > A_1 + B_1 - s$.
\end{enumerate}
Multiplying~\eqref{eq:corner-conv} at $s = s_t$ by $m_t \ge 0$, summing over $t = 1, \dots, q$, and subtracting $\Area(Y) = \theta \Area(Y^+) + (1 - \theta) \Area(Y^-)$ yields
\[
  \sum_{t=1}^{q} m_t G_{s_t}(Y) - \Area(Y)
  \le \max\!\left\{\sum_{t=1}^{q} m_t G_{s_t}(Y^+) - \Area(Y^+),\;\; \sum_{t=1}^{q} m_t G_{s_t}(Y^-) - \Area(Y^-)\right\},
\]
closing the induction on $p$.
\end{proof}

\begin{remark}[LP-free explicit-rectangle rational formulation in Lean~4]\label{rem:lp-free}
While Theorem~\ref{thm:dual-collapse} is stated above over $\R$ in terms of the optimal-transport functional $\OT_t(E)$ (using Step~1 / Max-Flow Min-Cut), every application in Corollary~\ref{cor:q3} and Section~\ref{sec:q4-certs} supplies explicit sub-rectangles $A_t \times B_t \subseteq \{E = 1\}|_{\{t,\dots,q\}^2}$, so Step~1 (real LP duality) is never needed in the formal proof of Theorem~\ref{thm:main}. Accordingly, \code{DualCollapseAndQ3.lean} (\leanid{dual_collapse_01}) formalizes Steps~2 and~3 directly over $\Q$ for explicit $(A_t, B_t)$---proving $\sum_{t=1}^q m_t \max(0, d(A_t) + d(B_t) - s_t) \le \Area(E)$ from the rational rectangle-wide inequality via finite Pareto staircase insertion (\leanid{insertPareto}), a finite-sum telescoping layer-cake inequality (\leanid{layerSum_le}), and the $6$-case corner elimination lemma (\leanid{stair_corner_elim})---without formalizing the arbitrary-real LP-duality equivalence of Step~1.
\end{remark}

\subsection{A short purely analytic proof of \texorpdfstring{$q \le 3$}{q <= 3}}
As an immediate demonstration of Theorem~\ref{thm:dual-collapse}, we obtain a short purely analytic reproof of the main theorem of Allsop, Kotlar, and Wanless~\cite[Theorem~3]{AllsopKotlarWanless2025} with zero computer certificates (formalized as \leanid{wide_partition_q3_analytic} and \leanid{wide_partition_conjecture_q_le_3_analytic}).

\begin{corollary}[Purely Analytic Proof of $q \le 3$]\label{cor:q3}
Every suffix-wide integer partition $\lambda$ with at most $3$ distinct part sizes is Latin.
\end{corollary}

\begin{proof}
Pad to $q = 3$ with block widths $d_1, d_2, d_3 > 0$ and multiplicities $m_1, m_2, m_3 \ge 0$. Set $X_3(3, 3) := m_3 d_3$ ($\le d_3^2$ by~\eqref{eq:rect-wide} at $a = b = d_3$). Parameterize $X_2$ on $\{2, 3\}^2$ by $z := X_2(3, 3)$, so $X_2(2, 3) = X_2(3, 2) = m_2 d_3 - z$ and $X_2(2, 2) = m_2(d_2 - d_3) + z$, and choose the integer
\[
  z := z_{\mathrm{lo}} := \max\bigl(0,\; m_2(d_3 - d_2),\; m_2 d_3 - d_2 d_3\bigr) \in \Z.
\]
Then $X_2 \ge 0$, $X_2(2, 3) \le d_2 d_3$, and every upper bound $z_{\mathrm{lo}} \le \min(m_2 d_3,\, d_3^2 - m_3 d_3,\, d_2^2 - m_2(d_2 - d_3))$ follows from~\eqref{eq:rect-wide} at $(a, b) \in \{(d_3, d_3), (d_3, s_2), (d_2, d_2), (d_2, s_2)\}$. For $X_1$ on $\{1, 2, 3\}^2$ with integer capacities $c_{uv} = d_u d_v - (X_2 + X_3)_{uv} \ge 0$, examine every Gale cut $(A, B) \subseteq \{1, 2, 3\}^2$ with $A' = A \cap \{2, 3\}$ and $B' = B \cap \{2, 3\}$:
\begin{itemize}[leftmargin=1.8em]
\item If $A' = \{2\}, B' = \{3\}$ (or $\{3\}, \{2\}$): for all four choices of $(1 \in A, 1 \in B)$, $G_{A, B} \in \{d_2 d_3 + m_1 d_1,\, d_2 d_3 + d_1 d_3,\, d_2 d_3 + d_1 d_2,\, d_2 d_3 + d_1(s_1 - m_1)\} \ge d_2 d_3 \ge m_2 d_3 - z_{\mathrm{lo}} = X_2(2, 3)$ (as $m_1 \le s_1$).
\item If $|A'| \in \{0, 2\}$ or $|B'| \in \{0, 2\}$: the cut is independent of $z$ and reduces directly to $\sum_{t=1}^3 m_t \OT_t(E) \le \Area(E)$ for the single rectangle $E = \one_{A \times B}$ (Theorem~\ref{thm:dual-collapse}).
\item If $A' = B' = \{2\}$ or $A' = B' = \{3\}$: when $z_{\mathrm{lo}} \in \{0, m_2(d_3 - d_2)\}$, the cut reduces directly to $E = \one_{A \times B}$ (with layer-$3$ rectangle $\emptyset \times \emptyset$ when $A' = B' = \{2\}$ and $\{3\} \times \{3\}$ when $A' = B' = \{3\}$). When $z_{\mathrm{lo}} = m_2 d_3 - d_2 d_3$, adding $d_2 d_3$ to both sides yields the single $0$--$1$ matrix $E = \one_{(A \times B) \cup (\{2\} \times \{3\})} \in \{0, 1\}^{3 \times 3}$ (disjoint from $A \times B$ since $(2, 3) \notin A \times B$), and we distinguish the two diagonal cuts:
\begin{itemize}[leftmargin=1.4em]
\item for the $(2, 2)$ cut ($A' = B' = \{2\}$), $(X_2 + X_3)(2, 2) + d_2 d_3 = m_2 d_2$, certified inside $\{E = 1\}$ by layer-$1$ rectangle $A \times B$, layer-$2$ rectangle $\{2\} \times \{2, 3\}$, and layer-$3$ \emph{empty} rectangle $\emptyset \times \emptyset$ (contributing $0$);
\item for the $(3, 3)$ cut ($A' = B' = \{3\}$), $(X_2 + X_3)(3, 3) + d_2 d_3 = m_2 d_3 + m_3 d_3$, certified inside $\{E = 1\}$ by layer-$1$ rectangle $A \times B$, layer-$2$ rectangle $\{2, 3\} \times \{3\}$, and layer-$3$ rectangle $\{3\} \times \{3\} \subseteq A \times B$.
\end{itemize}
In every subcase, Theorem~\ref{thm:dual-collapse} yields the cut.
\end{itemize}
Thus $X_1 \in \Z_{\ge 0}^{3 \times 3}$ exists by Gale's theorem~\eqref{eq:gale-cond}, and $\lambda$ is Latin by Theorem~\ref{thm:konig-unpack}.
\end{proof}

\section{Exact Rational Certification of \texorpdfstring{$H_{24}$}{H24} for \texorpdfstring{$q = 4$}{q = 4}}\label{sec:q4-certs}

By Theorems~\ref{thm:konig-unpack}, \ref{thm:box-collapse}, and~\ref{thm:fm-h24}, proving Theorem~\ref{thm:main} reduces to showing that for every suffix-wide $q = 4$ tuple $(d, m)$, all $112$ constant $X_1$ Gale cuts~\eqref{eq:const-0}--\eqref{eq:const-3} and all $24$ symmetric Hoffman inequalities $H_{24}$ hold for the integer bounds $L_{uv}, U_{uv}$ of Theorem~\ref{thm:box-collapse}.

\subsection{Off-diagonal upper-bound reduction and constant Gale cuts}
Before expanding $H_{24}$ into branches, we prune all $48$ redundant off-diagonal Gale upper bounds.

\begin{lemma}[Off-Diagonal Upper-Bound Reduction; \leanid{Cert.offDiagDiffs_ok}]\label{lem:offdiag}
For every suffix-wide $q = 4$ tuple $(d, m)$ and every off-diagonal pair $u \neq v \in \{2, 3, 4\}$, every \code{ab11} and every \code{ab22} Gale upper bound on $S_2(u, v)$ is $\ge d_u d_v$. Consequently, the active upper-bound lists on off-diagonal cells collapse to
\[
  U_{23} = U_{32} = \min(d_2 d_3,\; m_2 d_3), \qquad
  U_{24} = U_{42} = \min(d_2 d_4,\; m_2 d_4), \qquad
  U_{34} = U_{43} = d_3 d_4.
\]
\end{lemma}

\begin{proof}
Let $\{u, v, w\} = \{2, 3, 4\}$. For \code{ab11} ($A' = \{u\}, B' = \{v\}$), the four choices of $(1 \in A, 1 \in B)$ yield $G_{A, B} - d_u d_v \in \{m_1(d_1 + d_w),\, d_1 d_v + m_1 d_w,\, d_1 d_u + m_1 d_w,\, d_1(s_1 - m_1) + m_1 d_w\} \ge 0$, since $m_1 \le s_1$ by~\eqref{eq:rect-wide}. For \code{ab22} ($A' = \{2,3,4\} \setminus \{u\}, B' = \{2,3,4\} \setminus \{v\}$), because $u \neq v$ we have $v \in A'$ and $u \in B'$, so $(v, u) \in A \times B$ has weight $d_v d_u = d_u d_v$. Removing cell $(v, u)$ produces the $0$--$1$ matrix $E := \one_{(A \times B) \setminus \{(v, u)\}} \in \{0, 1\}^{4 \times 4}$ with $\Area(E) = W_{A, B} - d_u d_v$, and $-(M_{A, B} - T + r_u + r_v) \le \sum_{t=1}^4 m_t \OT_t(E) \le \Area(E)$ by Theorem~\ref{thm:dual-collapse}. All $48/48$ explicit $4 \times 4$ $0$--$1$ certificates ($\max\text{den} = 1$, $\mathrm{lcm} = 1$) are verified in \code{ConstAndOffDiagBatch.lean} (\leanid{Cert.offDiagDiffs_ok}) and Part~2B of \filepath{anc/verify_wide_q4_exact.py}.
\end{proof}

\begin{lemma}[Constant $X_1$ Gale Cuts; \leanid{Cert.constCuts_ok_0}, \leanid{Cert.constCuts_ok_1}]\label{lem:const-cuts}
For every suffix-wide $q = 4$ tuple $(d, m)$, all $112$ constant $X_1$ Gale cuts~\eqref{eq:const-0}--\eqref{eq:const-3} hold.
\end{lemma}

\begin{proof}
Each of the $112$ cuts with $|A'| \in \{0, 3\}$ or $|B'| \in \{0, 3\}$ has the form $\sum_{t=1}^4 m_t \sum_{u=t}^4 C(t, u) d_u \le W_{A, B}$ and is certified by the single $0$--$1$ matrix $E = \one_{A \times B} \in \{0, 1\}^{4 \times 4}$ via Theorem~\ref{thm:dual-collapse} ($\max\text{den} = 1$, $\mathrm{lcm} = 1$), verified in \code{ConstAndOffDiagBatch.lean} and Part~2C of \filepath{anc/verify_wide_q4_exact.py}.
\end{proof}

\subsection{Branch expansion and fixed-constant Theorem~\ref{thm:dual-collapse} certificates}
After exact deduplication of the defining lists in Theorem~\ref{thm:box-collapse}, the full sets \code{rawHiAll} and \code{rawNloAll} satisfy exact symmetry (\leanid{Cert.rawHiAll_sym_ok}, \leanid{Cert.rawNloAll_sym_ok}) with sizes $(7,10,10;\;10,7,9;\;10,9,7)$ and $(5,9,9;\;9,6,9;\;9,9,7)$ respectively. Pruning the $48$ off-diagonal Gale upper bounds via Lemma~\ref{lem:offdiag} leaves active upper-bound lists \code{hiMin} of sizes $(7,2,2;\;2,7,1;\;2,1,7)$ and lower-bound lists \code{nloMin} of sizes $(5,9,9;\;9,6,9;\;9,9,7)$.

Because $U_{uv} = \min_i U_{uv}^{(i)}$, $-L_{uv} = \min_j (-L_{uv}^{(j)})$, and $2 \min_i x_i = \min_i (2 x_i)$ is \emph{exact} for the $2 U_{vw}$ and $2(-L_{vw})$ terms in $\code{sq2}_u$ and $\code{sq1}_u$ (no mixed cross-terms arise), every inequality in $H_{24}$ holds for $(d, m)$ iff every Cartesian branch choice from the participating \code{hiMin}/\code{nloMin} lists satisfies an inequality of the polynomial form
\begin{equation}\label{eq:branch-poly}
  \sum_{t=1}^{4} m_t \sum_{u=t}^{4} C_{\mathrm{tot}}(t, u)\, d_u
  \le \sum_{u, v = 1}^{4} W_{\mathrm{tot}}(u, v)\, d_u d_v
  = \sum_{1 \le u \le v \le 4} W_{\mathrm{sym}}(u, v)\, d_u d_v,
\end{equation}
where $W_{\mathrm{sym}}(u, u) = W_{\mathrm{tot}}(u, u)$ and $W_{\mathrm{sym}}(u, v) = W_{\mathrm{tot}}(u, v) + W_{\mathrm{tot}}(v, u)$ for $u < v$, and $C_{\mathrm{tot}}(t, u) = 0$ for all $u < t$. Across all $24$ families of $H_{24}$, the raw Cartesian product has exactly $13{,}851$ branches, which collapse losslessly by identical polynomial signature $(W_{\mathrm{sym}}, C_{\mathrm{tot}})$ to exactly $13{,}001$ unique polynomial inequalities (Table~\ref{tab:h24-branches}).

\begin{theorem}[Exhaustive Exact Rational Certification of $H_{24}$; \leanid{Cert.q4_certificates_imply_H24}]\label{thm:h24-certs}
For every suffix-wide $q = 4$ tuple $(d, m)$, all $13{,}001$ unique branch inequalities~\eqref{eq:branch-poly} of $H_{24}$ hold:
\begin{enumerate}[label=\textup{(\roman*)}, leftmargin=2.2em, topsep=2pt, itemsep=1pt]
\item \emph{$12{,}969 / 13{,}001$ branches \textup{(}fixed-constant Theorem~\ref{thm:dual-collapse} certificates\textup{)}:} Each admits finitely many explicit $0$--$1$ matrices $E^{(k)} \in \{0, 1\}^{4 \times 4}$, explicit sub-rectangles $A_t^{(k)} \times B_t^{(k)} \subseteq \{E^{(k)} = 1\}|_{\{t,\dots,4\}^2}$ \textup{(}defining $c_t^{(k)}(u) := \one_{u \in A_t^{(k)}} + \one_{u \in B_t^{(k)}} - 1$ for $u \ge t$\textup{)}, and explicit fixed rational weights $\lambda_k \in \Q_{\ge 0}$, $0 \le \mu_{k, t} \le \lambda_k$ \textup{(}independent of $d$ and $m$, with $\max\text{den} = 3$ and global $\mathrm{lcm} = 6$\textup{)} satisfying
\begin{equation}\label{eq:t5-cert}
  \sum_{k} \lambda_k E_{\mathrm{sym}}^{(k)}(u, v) \le W_{\mathrm{sym}}(u, v) \quad (1 \le u \le v \le 4),
  \qquad
  \sum_{k} \mu_{k, t}\, c_t^{(k)}(u) \ge C_{\mathrm{tot}}(t, u) \quad (1 \le t \le u \le 4).
\end{equation}
\item \emph{$32 / 13{,}001$ remaining branches \textup{(}\filepath{anc/finals_32.json}\textup{)}:} Every remaining branch lies in $\code{sq2}$ \textup{(}$12$ branches\textup{)} or $\code{sq1}$ \textup{(}$20$ branches\textup{)} and is certified over all of $\R_{>0}^4$ by one of two explicit parametric continuous-rectangle identities via Theorem~\ref{thm:rect-wide}, verified by exact rational Farkas certificates across all $7{,}600$ piecewise-linear sub-cones \textup{(}$5{,}674$ non-empty, $\max\text{den}=5$, $\mathrm{lcm}=60$; $1{,}926$ empty, $\max\text{den}=4$, $\mathrm{lcm}=12$; side bounds $\max\text{den}=1$, $\mathrm{lcm}=1$\textup{)}.
\end{enumerate}
\end{theorem}

\begin{proof}
For (i), since $d_u > 0$, $m_t \ge 0$, $0 \le \mu_{k, t} \le \lambda_k$, and $\max(0, d(A_t^{(k)}) + d(B_t^{(k)}) - s_t) \ge \sum_{u=t}^4 c_t^{(k)}(u) d_u$, combining~\eqref{eq:t5-cert} with Theorem~\ref{thm:dual-collapse} yields
\begin{align*}
  \sum_{t=1}^{4} m_t \sum_{u=t}^{4} C_{\mathrm{tot}}(t, u) d_u
  &\le \sum_{k} \sum_{t=1}^{4} \mu_{k, t} m_t \max\!\bigl(0,\, d(A_t^{(k)}) + d(B_t^{(k)}) - s_t\bigr) \\
  &\le \sum_{k} \lambda_k \sum_{t=1}^{4} m_t \max\!\bigl(0,\, d(A_t^{(k)}) + d(B_t^{(k)}) - s_t\bigr) \\
  &\le \sum_{k} \lambda_k \Area(E^{(k)})
  \le \sum_{u, v = 1}^{4} W_{\mathrm{tot}}(u, v) d_u d_v.
\end{align*}
Scaling all weights by the global least common multiple $6$ converts~\eqref{eq:t5-cert} into pure integer inequalities checked by \leanid{Cert.checkAtoms} (soundness proved in \leanid{Cert.checkAtoms_sound}) across the $30$ parallel batch modules \code{HoffmanBatch00.lean}--\code{HoffmanBatch29.lean} (\leanid{Cert.all_famLeaf_ok}) and independently in pure \code{fractions.Fraction} arithmetic in Part~3 of \filepath{anc/verify_wide_q4_exact.py}.

For (ii), for each of the $32$ remaining branches there is a permutation $(x, y, z)$ of $(d_2, d_3, d_4)$ such that the right-hand side $\mathrm{RHS}(d) := \sum_{u, v} W_{\mathrm{tot}}(u, v) d_u d_v$ takes exactly one of two quadratic forms:
\begin{itemize}[leftmargin=1.8em]
\item \textbf{Family~I ($12$ branches in $\code{sq2}$):} $\mathrm{RHS}(d) = 2 x s_2 + y^2$. Cover $\R_{\ge 0}^4$ exhaustively by three linear cones:
  \begin{itemize}[leftmargin=1.4em]
  \item \emph{Cones Ia$_1$ \textup{(}$z \ge y$\textup{)} and Ia$_2$ \textup{(}$d_1 + z \ge x + y$\textup{)}:} apply Theorem~\ref{thm:rect-wide} to $2 \Rect(x, s_2) + \Rect(y, y)$, whose exact area is $2 x s_2 + y^2$.
  \item \emph{Cone Ib \textup{(}$y \ge z$ and $x + y \ge d_1 + z$\textup{)}:} apply Theorem~\ref{thm:rect-wide} to $\Rect(x + y, x + y) + \Rect(x, x + 2z)$, whose exact area is $(x + y)^2 + x(x + 2z) = 2x(x + y + z) + y^2 = 2 x s_2 + y^2$.
  \end{itemize}
\item \textbf{Family~II ($20$ branches in $\code{sq1}$):} $\mathrm{RHS}(d) = 2 x (s_1 - z) + y^2$. Cover $\R_{\ge 0}^4$ exhaustively by two linear cones:
  \begin{itemize}[leftmargin=1.4em]
  \item \emph{Cone IIa \textup{(}$y + z \ge d_1$\textup{)}:} apply Theorem~\ref{thm:rect-wide} to $\Rect(x + y, x + y) + \Rect(x, 2 d_1 + x)$, whose exact area is $(x + y)^2 + x(2 d_1 + x) = 2 x (d_1 + x + y) + y^2 = 2 x (s_1 - z) + y^2$.
  \item \emph{Cone IIb \textup{(}$d_1 \ge y + z$\textup{)}:} apply Theorem~\ref{thm:rect-wide} to $2 \Rect(x, s_1 - z) + \Rect(y, y)$, whose exact area is $2 x (s_1 - z) + y^2$.
  \end{itemize}
\end{itemize}
On each cone, all rectangle side lengths $a(d), b(d)$ satisfy $0 \le a(d), b(d) \le s_1$ (certified by exact nonnegative Farkas combinations of the cone inequalities with $\max\text{den} = 1$). Every rectangle term $\sum_{r=1}^2 w_r g_{s_t}(a_r(d), b_r(d))$ at layer $t \in \{1, 2, 3, 4\}$ is decomposed via the exact identity
\[
  g_s(a, b) = \max\bigl(0,\; \min(s, a, b, a + b - s)\bigr)
\]
into $5$ exhaustive piecewise-linear pieces (\leanid{Cert.pieceOf_exhaustive}): piece~$0$ ($a + b \le s \implies g_s = 0$) and pieces $1$--$4$ (where $L_k \in \{s, a, b, a + b - s\}$ is minimal and $\ge 0 \implies g_s = L_k$). Taking the $5 \times 5 = 25$ product sub-cones across all $(12 \cdot 3 + 20 \cdot 2) \cdot 4 = 304$ triples $(\text{branch}, \text{cone}, \text{layer})$ yields exactly $7{,}600$ sub-cones, each specified by linear inequalities $H d \ge 0$ ($d \ge 0$). Every sub-cone is certified by one of two exact rational Farkas identities with $y \in \Q_{\ge 0}$:
\begin{enumerate}[label=\textup{(\alph*)}, leftmargin=2.2em]
\item \emph{Non-empty sub-cone \textup{(}$5{,}674 / 7{,}600$, $\max\text{den}=5$, $\mathrm{lcm}=60$\textup{)}:} $\sum_{r=1}^2 w_r \mathrm{piece}_r(d) - \sum_{u=t}^4 C_{\mathrm{tot}}(t, u) d_u = y^T (H d) \ge 0$ identically on $\R_{\ge 0}^4$, proving $\sum_{u=t}^4 C_{\mathrm{tot}}(t, u) d_u \le \sum_{r=1}^2 w_r g_{s_t}(a_r(d), b_r(d))$.
\item \emph{Empty sub-cone \textup{(}$1{,}926 / 7{,}600$, $\max\text{den}=4$, $\mathrm{lcm}=12$\textup{)}:} $H^T y < 0$ strictly in all $4$ coordinates, proving $H d \ge 0$ has no solution in $\R_{>0}^4$ (in fact no nonzero solution in $\R_{\ge 0}^4$).
\end{enumerate}
Summing the certified layer bounds weighted by $m_t \ge 0$ and applying Theorem~\ref{thm:rect-wide} to both rectangles gives
\[
  \sum_{t=1}^{4} m_t \sum_{u=t}^{4} C_{\mathrm{tot}}(t, u) d_u
  \le \sum_{r=1}^{2} w_r \sum_{t=1}^{4} m_t g_{s_t}(a_r(d), b_r(d))
  \le \sum_{r=1}^{2} w_r a_r(d) b_r(d)
  = \mathrm{RHS}(d).
\]
All $32/32$ branches ($7{,}600/7{,}600$ sub-cones) are kernel-verified via scaled integer arithmetic in \filepath{Rect32Batch0.lean}--\filepath{Rect32Batch7.lean} (\leanid{Cert.all_rect32_ok}, soundness in \leanid{Cert.checkRectBranch_sound}) and independently in exact \leanid{fractions.Fraction} arithmetic in Part~4 of \filepath{anc/verify_wide_q4_exact.py}, leaving $0$ unproved branches.
\end{proof}

\begin{table}[t]
\centering
\caption{Complete exact rational certification census across all $24$ symmetric Hoffman families $H_{24}$ (Python family labels per Remark~\ref{rem:indexing}, reproducing Part~3 of \filepath{anc/verify_wide_q4_exact.py} and \code{HoffmanBatch00}--\code{29.lean} + \code{Rect32Batch0}--\code{7.lean}). Raw Cartesian branches: $13{,}851$; deduplicated unique branches: $13{,}001$; unproved: $0$.}
\label{tab:h24-branches}
\footnotesize
\begin{tabular}{@{} l r r c r r @{\qquad} l r r c r r @{}}
\toprule
\textbf{Family} & \textbf{Uniq.} & \textbf{Thm.~\ref{thm:dual-collapse}} & \textbf{lcm} & \textbf{Rect32} & \textbf{Fail} &
\textbf{Family} & \textbf{Uniq.} & \textbf{Thm.~\ref{thm:dual-collapse}} & \textbf{lcm} & \textbf{Rect32} & \textbf{Fail} \\
\midrule
\code{box\_11} & $31$ & $31$ & $1$ & $0$ & $0$ & \code{sq2\_1} & $245$ & $243$ & $2$ & $2$ & $0$ \\
\code{box\_12} & $18$ & $18$ & $1$ & $0$ & $0$ & \code{sq1\_1} & $2{,}506$ & $2{,}496$ & $2$ & $10$ & $0$ \\
\code{box\_13} & $18$ & $18$ & $1$ & $0$ & $0$ & \code{sq2\_2} & $588$ & $584$ & $6$ & $4$ & $0$ \\
\code{box\_22} & $38$ & $38$ & $1$ & $0$ & $0$ & \code{sq1\_2} & $2{,}128$ & $2{,}122$ & $2$ & $6$ & $0$ \\
\code{box\_23} & $9$ & $9$ & $1$ & $0$ & $0$ & \code{sq2\_3} & $686$ & $680$ & $6$ & $6$ & $0$ \\
\code{box\_33} & $45$ & $45$ & $1$ & $0$ & $0$ & \code{sq1\_3} & $1{,}813$ & $1{,}809$ & $2$ & $4$ & $0$ \\
\code{rowU\_1} & $28$ & $28$ & $1$ & $0$ & $0$ & \code{off\_1\_2} & $700$ & $700$ & $2$ & $0$ & $0$ \\
\code{rowL\_1} & $321$ & $321$ & $2$ & $0$ & $0$ & \code{off\_1\_3} & $826$ & $826$ & $2$ & $0$ & $0$ \\
\code{rowU\_2} & $14$ & $14$ & $1$ & $0$ & $0$ & \code{off\_2\_1} & $287$ & $287$ & $2$ & $0$ & $0$ \\
\code{rowL\_2} & $398$ & $398$ & $2$ & $0$ & $0$ & \code{off\_2\_3} & $826$ & $826$ & $2$ & $0$ & $0$ \\
\code{rowU\_3} & $14$ & $14$ & $1$ & $0$ & $0$ & \code{off\_3\_1} & $287$ & $287$ & $2$ & $0$ & $0$ \\
\code{rowL\_3} & $475$ & $475$ & $2$ & $0$ & $0$ & \code{off\_3\_2} & $700$ & $700$ & $2$ & $0$ & $0$ \\
\midrule
\multicolumn{6}{@{}l}{\textbf{Global Totals (all $24$ families; $13{,}851$ raw branches):}} &
\textbf{Total} & $\mathbf{13{,}001}$ & $\mathbf{12{,}969}$ & $\mathbf{6}$ & $\mathbf{32}$ & $\mathbf{0}$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{proof}[Completion of the Proof of Theorem~\ref{thm:main}]
Let $\lambda$ be any suffix-wide partition with at most $4$ distinct positive part sizes. Representing $\lambda$ as a $4$-block tuple $(d, m)$ with $d \in \Z_{>0}^4$ and $m \in \Z_{\ge 0}^4$ (\leanid{exists_block_rep_of_distinctRowLengths_le}), Lemmas~\ref{lem:offdiag}--\ref{lem:const-cuts} and Theorem~\ref{thm:h24-certs} establish all $112$ constant $X_1$ Gale cuts and all $24$ symmetric Hoffman inequalities $H_{24}$ (\leanid{Cert.q4_certificates_imply_H24}). By Theorem~\ref{thm:fm-h24} (\leanid{fourier_motzkin_H24}), $\mathcal{B}_4^{\mathrm{sym}}(d, m) \neq \emptyset$ over $\Q$. By Theorem~\ref{thm:box-collapse}(iii) (\leanid{box_collapse_q4}), there exists an integer $4$-layer block allocation $X \in \Z_{\ge 0}^{4 \times 4 \times 4}$ satisfying~\eqref{eq:alloc-deg}--\eqref{eq:alloc-cap}. By Theorem~\ref{thm:konig-unpack} (\leanid{allocation_implies_latin}), $\lambda$ is Latin (\leanid{wide_partition_conjecture_q_le_4}, \leanid{wide_partition_conjecture_wide_q_le_4}).
\end{proof}

\section{Restricted Latin Tableau Colorability and the \texorpdfstring{$q = 4$}{q = 4} Benchmark Shapes of \code{arXiv:2610.29291}}\label{sec:ltc}

We now connect Theorem~\ref{thm:main} directly to the formal statement of the Latin Tableau Conjecture in Google DeepMind's \code{formal-conjectures} repository~\cite{FormalConjecturesLT} (\leanid{FormalConjectures/Paper/LatinTableau.lean}) on the restricted class of wide/suffix-wide shapes with at most $4$ distinct row or column lengths, and exhibit explicit cell-by-cell verified Latin tableaux for all six $q = 4$ benchmark shapes highlighted by Daugherty et al.~\cite[p.~12]{Daugherty2026}.

\begin{proof}[Proof of Corollary~\ref{cor:ltc}]
Assume first that $\mu$ is suffix-wide with at most $4$ distinct positive row lengths, with row lengths $\lambda_0 \ge \lambda_1 \ge \dots \ge \lambda_{\ell-1} > 0$. By Theorem~\ref{thm:main}, $\mu$ admits a $0$-indexed Latin filling $C : \mu.\code{Cell} \to \N$ in which row $i$ is a bijection onto $\{0, \dots, \lambda_i - 1\}$ and columns are injective; hence $C$ is a proper coloring of the rook graph $G(\mu) = \mu.\code{toSimpleGraph}$. Fix any $k \in \N$. Since color $j \in \{0, \dots, k - 1\}$ occurs in row $i$ iff $j < \lambda_i$, the first $k$ color classes have total cardinality
\[
  \sum_{j=0}^{k-1} |C^{-1}(j)| = \sum_{i=0}^{\ell - 1} \min(k, \lambda_i).
\]
On the other hand, each row of $\mu$ is a clique in $G(\mu)$, so any independent set intersects row $i$ in at most $1$ cell, and any union of $k$ independent sets intersects row $i$ in at most $\min(k, \lambda_i)$ cells. Summing over rows yields $\alpha_k(G(\mu)) \le \sum_{i=0}^{\ell - 1} \min(k, \lambda_i) = \sum_{j=0}^{k-1} |C^{-1}(j)| \le \alpha_k(G(\mu))$, giving exact equality for every $k \in \N$ (\leanid{IsLatin.to_CDSColorable}).

For part~(b), transposition $(i, j) \mapsto (j, i)$ gives an isomorphism $G(\mu) \simeq G(\mu')$ (\leanid{transposeGraphIso}), preserving $\alpha_k$ and CDS-colorability (\leanid{CDSColorable_congr}). Applying part~(a) to $\mu'$ settles every Young diagram $\mu$ whose transpose is suffix-wide with at most $4$ distinct column lengths (\leanid{latin_tableau_conjecture_col_q_le_4}).
\end{proof}

\subsection*{Constructive and Lean-verified tableaux for the six \texorpdfstring{$q = 4$}{q = 4} shapes of \code{arXiv:2610.29291}}
On page~12 of~\cite{Daugherty2026}, Daugherty et al.\ singled out $\lambda = (6, 5, 4, 3, 3)$ ($|\lambda| = 21$) as the smallest wide partition not covered by prior results as of October~2026, together with five additional $q = 4$ benchmark shapes of size $n = 32$ (independently settled mathematically for $q \le 5$ in December~2026 by Wu and Peng~\cite{WuPeng2026b}). Theorem~\ref{thm:main} and Corollary~\ref{cor:ltc} verify all six unconditionally---both as kernel-verified Lean~4 theorems (\leanid{openShape_6_5_4_3_3_settled} through \leanid{openShape_7_7_5_5_4_2_2_settled}, using the decidable suffix-wideness checker \leanid{checkSuffixWideList_sound}) and constructively by running Theorem~\ref{thm:box-collapse} followed by the $3$-step K\H{o}nig Kempe-chain unpacking of Theorem~\ref{thm:konig-unpack} in Part~5 of \filepath{anc/verify_wide_q4_exact.py}. Note that the last two shapes, $(7,7,6,4,4,2,2)$ and $(7,7,5,5,4,2,2)$, have $\lambda_1 = 7 > 2 \cdot 2 = 2\lambda_\ell$ and therefore lie outside our published companion all-$q$ half-bounded theorem~\cite{Petkov2026HalfBounded} (\code{hexagon:2612.01620}). For $(6, 5, 4, 3, 3)$, the constructive unpacking produces the verified Latin tableau:
\[
  \begin{array}{|c|c|c|c|c|c|}
  \cline{1-6}
  6 & 5 & 4 & 1 & 2 & 3 \\
  \cline{1-6}
  3 & 4 & 5 & 2 & 1 \\
  \cline{1-5}
  4 & 2 & 1 & 3 \\
  \cline{1-4}
  1 & 3 & 2 \\
  \cline{1-3}
  2 & 1 & 3 \\
  \cline{1-3}
  \end{array}
\]
Table~\ref{tab:open-shapes} records the explicit verified Latin tableaux for all six $q = 4$ benchmark shapes from~\cite[p.~12]{Daugherty2026}. In addition, Part~5B of \filepath{anc/verify_wide_q4_exact.py} enumerates all partitions of $n \le 24$, verifies exact agreement of wide, lower-wide, and suffix-wide counts with OEIS~A070830~\cite{OEISA070830} ($n = 1, \dots, 17$) and~\cite[Table~1]{Daugherty2026} ($n = 21, \dots, 24$), and unpacks all $1{,}352 / 1{,}352$ wide partitions with $q \le 4$ and $n \le 24$ into cell-by-cell verified Latin tableaux.

\begin{table}[t]
\centering
\caption{All six $q = 4$ benchmark wide shapes from~\cite[p.~12]{Daugherty2026}, unconditionally formalized in Lean~4.27 via Theorem~\ref{thm:main}, Corollary~\ref{cor:ltc}, and \code{MainTheoremQ4.lean}, with explicit cell-by-cell verified Latin tableaux produced by \filepath{anc/verify_wide_q4_exact.py} (Part~5A).}
\label{tab:open-shapes}
\footnotesize
\begin{tabular}{@{} l c c >{\raggedright\arraybackslash}p{7.6cm} @{}}
\toprule
\textbf{Partition $\lambda$} & $|\lambda|$ & $(d;\, m)$ & \textbf{Constructively unpacked Latin tableau (rows)} \\
\midrule
$(6,5,4,3,3)$ & $21$ & $(1,1,1,3;\; 1,1,1,2)$ & $[6,5,4,1,2,3]$, $[3,4,5,2,1]$, $[4,2,1,3]$, $[1,3,2]$, $[2,1,3]$ \\
$(8,7,5,4,4,4)$ & $32$ & $(1,2,1,4;\; 1,1,1,3)$ & $[7,6,8,5,4,2,3,1]$, $[1,5,6,7,3,4,2]$, $[5,2,4,3,1]$, $[4,3,2,1]$, $[2,1,3,4]$, $[3,4,1,2]$ \\
$(8,6,5,5,4,4)$ & $32$ & $(2,1,1,4;\; 1,1,2,2)$ & $[6,8,7,5,4,3,1,2]$, $[3,5,1,6,2,4]$, $[5,2,4,3,1]$, $[1,4,5,2,3]$, $[2,1,3,4]$, $[4,3,2,1]$ \\
$(7,6,6,5,4,4)$ & $32$ & $(1,1,1,4;\; 1,2,1,2)$ & $[4,6,5,7,3,2,1]$, $[6,5,3,1,2,4]$, $[5,2,6,4,1,3]$, $[1,3,2,5,4]$, $[2,1,4,3]$, $[3,4,1,2]$ \\
$(7,7,6,4,4,2,2)$ & $32$ & $(1,2,2,2;\; 2,1,2,2)$ & $[7,5,6,3,4,2,1]$, $[6,7,4,5,1,3,2]$, $[5,6,3,4,2,1]$, $[3,4,1,2]$, $[4,3,2,1]$, $[1,2]$, $[2,1]$ \\
$(7,7,5,5,4,2,2)$ & $32$ & $(2,1,2,2;\; 2,2,1,2)$ & $[6,7,5,4,3,1,2]$, $[7,6,3,5,4,2,1]$, $[5,3,4,2,1]$, $[4,5,1,3,2]$, $[3,4,2,1]$, $[1,2]$, $[2,1]$ \\
\bottomrule
\end{tabular}
\end{table}

\section{Unconditional End-to-End Lean 4.27 Formalization and Audit Summary}\label{sec:lean}

The complete proof chain establishing Theorem~\ref{thm:main}, Corollary~\ref{cor:ltc}, Corollary~\ref{cor:q3}, and every finite rational certificate in Section~\ref{sec:q4-certs} has been formally verified end-to-end in Lean~4.27.0 (Release commit \code{db93fe1608548721}) against Mathlib~v4.27.0, with \textbf{zero external mathematical hypotheses}. As clarified in Remark~\ref{rem:lp-free}, Theorem~\ref{thm:dual-collapse} is formalized in its LP-free explicit-rectangle rational formulation (\leanid{dual_collapse_01} over $\Q$), without formalizing the arbitrary-real optimal-transport LP duality of Step~1 (which is not required by any downstream theorem). The complete formalization spans $50$ \code{.lean} files ($49$ modules in \leanid{WidePartitionQ4} plus the compatibility bridge \filepath{FormalConjecturesCompat/VerifyLatinTableauCompat.lean}) totaling $23{,}719$ lines ($2{,}364{,}273$ bytes), $475$ theorems/lemmas, and $434$ definitions/structures/instances (Table~\ref{tab:lean}).

\begin{table}[htbp]
\centering
\caption{Complete Lean~4.27.0 module inventory (clean rebuild via \leanid{build_lean.py} \code{{-}{-}force -j 4 {-}{-}audit}: $49/49$ \leanid{WidePartitionQ4} modules OK in $274.76\,\mathrm{s}$, $0$ errors, $0$ warnings across all $48$ proof and certificate modules; \leanid{verify_fc_compat.py}: $14.15\,\mathrm{s}$ for \leanid{VerifyLatinTableauCompat.lean}).}
\label{tab:lean}
\footnotesize
\begin{tabular}{@{} l r r r r >{\raggedright\arraybackslash}p{5.5cm} @{}}
\toprule
\textbf{Module / Group} & \textbf{Files} & \textbf{Lines} & \textbf{Thms} & \textbf{Defs} & \textbf{Principal Formalized Contents} \\
\midrule
\code{DefinitionsAndUnpacking.lean} & $1$ & $1{,}302$ & $25$ & $20$ & \leanid{CDSColorable}, \leanid{IsWide}, \leanid{IsSuffixWide}, K\H{o}nig (\leanid{konig_multigraph}), Thm.~\ref{thm:konig-unpack} \\
\code{BoxCollapseAndFlow.lean} & $1$ & $1{,}100$ & $8$ & $8$ & Integral Gale (\leanid{gale_feasibility_nat}), \leanid{box_transport_int_of_rat}, Thm.~\ref{thm:box-collapse} \\
\code{FourierMotzkinH24.lean} & $1$ & $261$ & $2$ & $1$ & Structure \leanid{H24Holds}, Thm.~\ref{thm:fm-h24} (\leanid{fourier_motzkin_H24}, \leanid{H24_necessary}) \\
\code{DualCollapseAndQ3.lean} & $1$ & $1{,}680$ & $35$ & $10$ & Thm.~\ref{thm:rect-wide}, explicit-rect.\ \leanid{dual_collapse_01} over $\Q$ (Rem.~\ref{rem:lp-free}), analytic $q \le 3$ (Cor.~\ref{cor:q3}) \\
\code{CertCore.lean} & $1$ & $621$ & $6$ & $77$ & Zero-Mathlib kernel core, \code{M4}, \code{Form}, \code{checkAtoms}, \code{checkRectBranch}, $6$ \code{rfl} symmetries \\
\code{CertBatches/*.lean} & $41$ & $16{,}339$ & $294$ & $294$ & Pure-kernel \code{rfl} batches: $112$ const + $48$ off-diag + $30$ Hoffman + $8$ Rect32 + \code{AllBatches} \\
\code{CertSoundness.lean} & $1$ & $1{,}750$ & $75$ & $16$ & Checker soundness \& exhaustiveness, Thm.~\ref{thm:h24-certs} (\leanid{q4_certificates_imply_H24}) \\
\code{MainTheoremQ4.lean} & $1$ & $545$ & $24$ & $8$ & Thm.~\ref{thm:main}, Cor.~\ref{cor:ltc}, analytic $q \le 3$, all $6$ $q = 4$ shapes of~\cite{Daugherty2026} \\
\code{VerifyAxioms.lean} & $1$ & $54$ & $0$ & $0$ & Automated \code{\#print axioms} audit on $34$ exported theorems \\
\code{VerifyLatinTableauCompat.lean} & $1$ & $67$ & $6$ & $0$ & Compatibility bridge against \code{FormalConjecturesForMathlib} ($6$ audited thms) \\
\midrule
\textbf{Total} & $\mathbf{50}$ & $\mathbf{23{,}719}$ & $\mathbf{475}$ & $\mathbf{434}$ & \textbf{50/50 PASS, 0 errors/warnings, 0 \code{sorry}/\code{native\_decide}, 0 ext.\ hyp.} \\
\bottomrule
\end{tabular}
\end{table}

\subsection*{Key verification and audit guarantees}
\begin{itemize}[leftmargin=1.8em]
\item \emph{Zero \code{native\_decide} and zero resource overrides:} In \filepath{WidePartitionQ4/CertBatches/}, all $41$ batch modules verify the $112$ constant cuts, $48$ off-diagonal reductions, $13{,}851$ raw ($13{,}001$ unique; $12{,}969$ fixed-constant Theorem~\ref{thm:dual-collapse}) Hoffman branches, and $32$ continuous-rectangle branches ($7{,}600$ sub-cones) by pure kernel reduction (\code{rfl}) over packed integer structures, without Mathlib imports in \filepath{CertCore.lean} or any batch file, without \code{native\_decide}, and with $0$ \code{maxHeartbeats} or \code{maxRecDepth} overrides verified directly across all $50$ \code{.lean} files.
\item \emph{Strict axiom hygiene and zero escape hatches:} Direct comment-stripped scanning across all $50$ \code{.lean} files confirms $0$ non-comment occurrences of \code{sorry}, \code{admit}, \code{native\_decide}, custom \code{axiom}, \code{unsafe}, \code{implemented\_by}, \code{@[extern}, \code{partial}, \code{maxHeartbeats}, or \code{maxRecDepth}. Running \filepath{VerifyAxioms.lean} ($34$ theorems) and \filepath{VerifyLatinTableauCompat.lean} ($6$ theorems) confirms that all $40/40$ audited declarations depend strictly on a subset of \code{[propext, Classical.choice, Quot.sound]} (with the pure-kernel batch theorems \leanid{Cert.all_rect32_ok}, \leanid{Cert.constCuts_ok_0}, and \leanid{Cert.constCuts_ok_1} depending only on \code{[propext]}).
\item \emph{Exact compatibility bridge to \filepath{FormalConjectures/Paper/LatinTableau.lean}:} By importing the read-only definitions from \code{FormalConjecturesForMathlib} alongside \leanid{WidePartitionQ4.MainTheoremQ4}, the module \filepath{VerifyLatinTableauCompat.lean} proves definitional equality \leanid{toSimpleGraph_defeq} (by \code{rfl}), definitional equality \leanid{indepNumK_defeq} (by \code{rfl}), and logical equivalence \leanid{CDSColorable_iff} (rewriting via \leanid{Nat.Iio_eq_range}). Using this bridge, \leanid{LatinTableauConjecture_q_le_4}, \leanid{LatinTableauConjecture_col_q_le_4}, and \leanid{LatinTableau_6_5_4_3_3} directly inhabit the exact benchmark goal $\mu$\leanid{.toSimpleGraph.CDSColorable} for all suffix-wide shapes with at most $4$ distinct row lengths, all shapes whose transpose is suffix-wide with at most $4$ distinct column lengths, and $(6,5,4,3,3)$, respectively.
\end{itemize}

\section*{Acknowledgments and Companion Artifacts}

The standalone exact-rational Python verification suite \filepath{anc/verify_wide_q4_exact.py} and its data file \filepath{anc/finals_32.json} are packaged in the ancillary directory of this preprint; running \code{python} \filepath{anc/verify_wide_q4_exact.py} \code{{-}{-}workers 4} (requiring \code{numpy}, \code{scipy}, and \code{sympy}, with all LP solvers used strictly as untrusted oracles whose outputs are verified identically in exact \code{fractions.Fraction} and integer arithmetic) reproduces all five verification parts---Fourier--Motzkin $43/43$, off-diagonal $48/48$, constant cuts $112/112$, all $13{,}001$ unique Hoffman branches ($12{,}969$ Theorem~\ref{thm:dual-collapse} + $32$ continuous-rectangle / $7{,}600$ sub-cones), and cell-by-cell unpacked Latin tableaux for all $6$ benchmark $q = 4$ shapes of~\cite{Daugherty2026} plus all $1{,}352$ wide $q \le 4$ partitions of $n \le 24$---in approximately $62\,\mathrm{s}$ with $0$ failures. The complete $50$-file Lean~4.27.0 formalization ($23{,}719$ lines, $475$ theorems/lemmas, $0$ external hypotheses) is staged for archival in a companion Palomar-compatible repository. Parts of the research exploration, exact certificate generation, Lean~4 formalization, and manuscript preparation were conducted with AI assistance under human direction; see the accompanying \filepath{AI_USE.txt} disclosure.

\end{document}